\documentclass[11pt,a4paper]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amssymb,amsthm,mathrsfs}
\usepackage[margin=29mm,top=28mm,bottom=27mm,headheight=23pt,headsep=14pt]{geometry}
\usepackage{microtype,xcolor,fancyhdr,titlesec}
\definecolor{ink}{HTML}{173146}
\definecolor{sea}{HTML}{08605F}
\definecolor{linegray}{HTML}{92AFB6}
\usepackage[pdfencoding=auto,psdextra,bookmarksnumbered=true,hypertexnames=false,colorlinks=true,
linkcolor=sea,citecolor=sea,urlcolor=sea,
pdftitle={BSD Formula at a Good Ordinary Prime},
pdfauthor={Yangyu Fan and Xin Wan},pdfsubject={The ordinary p-adic Birch and Swinnerton-Dyer formula}]{hyperref}
\newcommand{\Q}{\mathbb Q}
\newcommand{\Z}{\mathbb Z}
\newcommand{\F}{\mathbb F}
\newcommand{\Fp}{\mathbb F_p}
\newcommand{\Zp}{\mathbb Z_p}
\newcommand{\Qp}{\mathbb Q_p}
\newcommand{\LE}{\mathcal L_E}
\newcommand{\Iw}{\mathrm{Iw}}
\DeclareMathOperator{\Gal}{Gal}
\DeclareMathOperator{\Sel}{Sel}
\DeclareMathOperator{\Fitt}{Fitt}
\DeclareMathOperator{\length}{length}
\DeclareMathOperator{\coker}{coker}
\DeclareMathOperator{\Reg}{Reg}
\DeclareMathOperator{\ord}{ord}
\newcommand{\characteristic}{\operatorname{char}}
\DeclareFontFamily{U}{wntate}{}
\DeclareFontShape{U}{wntate}{m}{n}{<->wncyr10}{}
\newcommand{\Sha}{\mathord{\text{\usefont{U}{wntate}{m}{n}%
  \ifdefined\pdfliteral\pdfliteral direct{/Span << /ActualText <FEFF0428> >> BDC}\fi
  \char88\relax\ifdefined\pdfliteral\pdfliteral direct{EMC}\fi}}}
\newcommand{\upeq}{\mathrel{\overset{p}{\sim}}}
\newcommand{\tors}{\mathrm{tors}}
\newcommand{\cyc}{\mathrm{cyc}}
\newcommand{\history}[1]{\par\medskip\noindent\textbf{\color{ink}#1.}\enspace\ignorespaces}
\newenvironment{result}[1]{\par\addvspace{8pt plus 2pt minus 1pt}\noindent
  \textbf{\color{ink}#1.}\enspace\itshape\ignorespaces}
  {\par\addvspace{6pt plus 1pt minus 1pt}}
\newcommand{\arx}[1]{\href{https://arxiv.org/abs/#1}{arXiv:#1}}
\newcommand{\paper}[2]{\href{#1}{\emph{#2}}}
\renewcommand{\headrule}{\hbox to\headwidth{\color{linegray}\leaders\hrule height .45pt\hfill}}
\fancypagestyle{opening}{\fancyhead{}\renewcommand{\headrule}{}}
\titleformat{\section}{\large\bfseries\color{ink}}{\thesection.}{.55em}{}
\titleformat{\subsection}{\normalsize\bfseries\color{sea}}{\thesubsection.}{.55em}{}
\titlespacing*{\section}{0pt}{2.6ex plus .7ex minus .3ex}{1ex}
\titlespacing*{\subsection}{0pt}{2.1ex plus .6ex minus .2ex}{.65ex}
\newcommand{\itemref}[2]{\hyperlink{statement.#1}{#2}}
\begin{document}
\thispagestyle{opening}
\pdfbookmark[1]{Title and abstract}{opening}
\begin{center}
{\LARGE\bfseries\color{ink}BSD Formula at a Good Ordinary Prime\par}
\vspace{10pt}
{\large Yangyu Fan\qquad Xin Wan\par}
\end{center}
\begin{quotation}\small\noindent
\textbf{\color{sea}Abstract.}
Let $E/\Q$ be an elliptic curve and let $p$ be an odd prime of good ordinary reduction.
For irreducible $E[p]$, we compute the largest length of the cokernel of corestriction
on first Iwasawa cohomology at $(p)$ from a cyclic extension of degree $p^n$ ramified
at one auxiliary prime. It is the smaller of $n$ and the length of the second
Iwasawa cohomology group at $(p)$. Applying this formula to Kato's smoothed zeta
elements gives the individual divisibility at $(p)$ without an extra image hypothesis.
Product divisibilities based on the Eisenstein congruences of Skinner and Urban
then give the integral cyclotomic main conjecture in the non-CM irreducible case.
Together with the CM and Eisenstein theorems, this yields the ordinary $p$-adic
Birch and Swinnerton-Dyer formula up to a $p$-adic unit in arbitrary rank, assuming
finiteness of $\Sha(E/\Q)[p^\infty]$ and nondegeneracy of the cyclotomic height.
\end{quotation}
\section{Introduction}
Let $E/\Q$ have conductor $N$ and good ordinary reduction at $p>2$. Set
$r=\operatorname{rank}_{\Z} E(\Q)$, write $a_p=p+1-\#\widetilde E(\Fp)$, and
let $\alpha\in\Zp^\times$ be the unit root of $X^2-a_p X+p$.
We study the first nonzero Taylor coefficient of the cyclotomic $p$-adic
$L$-function at $s=1$. The main conjecture after inverting $p$ determines the
order of vanishing. To recover the valuation of the leading coefficient we must
also compare the two $\mu$-invariants. We do this by varying a single auxiliary prime.

\subsection{The leading term}
Fix a minimal N\'eron differential $\omega_E$ and the full real period
$\Omega_E=\int_{E(\mathbb R)}|\omega_E|$. Let $L_p(E,s)$ denote the branch for the
trivial finite character of the ordinary $p$-adic $L$-function of \cite{MTT}.
Our convention gives
\[
 L_p(E,1)=(1-\alpha^{-1})^2\,L(E,1)/\Omega_E.
\]
Let $h_p$ be the cyclotomic height in the logarithmic coordinate of \S6.5.
For a basis $(P_i)$ of $E(\Q)$ modulo torsion set
$\Reg_p(E)=\det(h_p(P_i,P_j))$, with empty determinant one.
Write $c_q(E)=[E(\Q_q):E_0(\Q_q)]$. For $a,b\in\Qp^\times$, write
$a\upeq b$ if $a/b\in\Zp^\times$.

\begin{result}{Theorem A}\hypertarget{statement.A}{}
The equality $\ord_{s=1}L_p(E,s)=r$ holds if and only if $\Sha(E/\Q)[p^\infty]$
is finite and $h_p$ is nondegenerate on $E(\Q)\otimes_{\Z}\Qp$.
Under these equivalent conditions,
\[
 \frac{L_p^{(r)}(E,1)}{r!}\upeq
 (1-\alpha^{-1})^2\Reg_p(E)
 \frac{\#\Sha(E/\Q)[p^\infty]\prod_{q\mid N}c_q(E)}
 {(\# E(\Q)_{\tors})^2}.\tag{1.1}
\]
\end{result}

If the full Tate--Shafarevich group is finite, its order may replace
$\#\Sha(E/\Q)[p^\infty]$ in (1.1). We impose no hypothesis on the complex analytic rank.

\begin{result}{Corollary 1.1}\hypertarget{statement.1.1}{}
Assume the height comparison and nondegeneracy in \cite[Theorem~A]{FW}.
Then $\ord_{s=1}L_p(E,s)=r$ is equivalent to finiteness of $\Sha(E/\Q)[p^\infty]$,
and either condition implies (1.1).
\end{result}
\noindent
Indeed, the additional assumption supplies the height condition in \itemref{A}{Theorem~A}.
Only this corollary uses the nondegeneracy assertion of \cite{FW}.

\subsection{The prime \texorpdfstring{$(p)$}{(p)} in the main conjecture}
Let $\Q_\infty/\Q$ be the cyclotomic $\Zp$-extension. Let $\gamma$ generate
$\Gamma=\Gal(\Q_\infty/\Q)$ topologically and let $\kappa\colon\Gamma\to1+p\Zp$
be the pro-$p$ cyclotomic character. Put
\[
 t=\gamma-1,\qquad \Lambda=\Zp[[\Gamma]]=\Zp[[t]],\qquad b=\log_p\kappa(\gamma).
\]
Let $\LE\in\Lambda[1/p]$ denote the primitive ordinary measure of (5.1), with
all Euler factors away from $p$ retained. Thus
$L_p(E,s)=\LE(\exp(b(s-1))-1)$. Write
\[
 X_E=\Sel_{p^\infty}(E/\Q_\infty)^\vee,\qquad
 (f_E)=\characteristic_\Lambda X_E.
\]
Here the Selmer group is the direct limit of the classical groups over the
finite layers, and $\vee$ denotes Pontryagin duality. Kato's theorem
\cite[Theorem~17.4]{Ka} gives torsion of $X_E$ and
$(\LE)\subseteq(f_E)$ over $\Lambda[1/p]$.

\begin{result}{Theorem B}\hypertarget{statement.B}{}
For every elliptic curve over $\Q$ and every odd prime of good ordinary reduction,
\[
 (\LE)=\characteristic_\Lambda X_E\qquad\text{in }\Lambda.
\]
\end{result}
\noindent
For $0\ne f\in\Lambda[1/p]$ let $\mu(f)$ be its valuation in the fraction field of
$D=\Lambda_{(p)}$, normalized by $v_D(p)=1$. It equals the minimum valuation of the
coefficients. Put $\Delta_E=\mu(\LE)-\mu(f_E)$. Once rational equality is known,
\itemref{B}{Theorem~B} is equivalent to $\Delta_E=0$. In particular, it does not require either
$\mu$-invariant to vanish.

\subsection{Previous work on the main conjecture and the leading term}
\noindent\textbf{\color{ink}The two conjectures.}\enspace
Mazur's control theorem \cite{Maz} related Selmer groups in a cyclotomic tower to
those at finite level. Mazur and Swinnerton-Dyer \cite[\S9.5, Conjecture~3]{MSD}
gave the analytic counterpart in terms of modular symbols. The main conjecture
compares the resulting power series up to a unit in $\Lambda$.
Schneider \cite{SchI,Sch} and Perrin-Riou \cite{PR82,PR} linked the leading term
of the algebraic series to a cyclotomic height and the arithmetic of $E/\Q$.
Mazur, Tate and Teitelbaum \cite{MTT} formulated the corresponding analytic
$p$-adic BSD conjecture. The distinction between a leading term and its valuation
matters here. The main conjecture leaves a unit undetermined. For formulations
in the good ordinary case see \cite[Theorem~6.1]{SW} and \cite[Theorem~1.7]{BMS}.

The congruence method has a separate history. Ribet \cite{Ri} constructed
unramified extensions from congruences of modular forms. Mazur and Wiles
\cite{MW} proved the classical main conjecture over $\Q$, and Wiles
\cite{Wi} used congruences of ordinary families in the totally real case.
There the analytic class number formula turns a one-sided bound into an
equality. For ordinary modular forms the complementary bound requires
another argument, as Skinner and Urban explain in \cite[\S1.3]{SU}.

\pdfbookmark[3]{Kato and the Skinner--Urban divisibility}{su}
\history{Kato and the Skinner--Urban divisibility}
For non-CM elliptic curves with irreducible $E[p]$, two different constructions
supply the two directions of the main conjecture. Kato's Euler system
\cite{Ka} bounds the Selmer group from above. In the notation of \S1.2 the
corresponding inclusion is $(\LE)\subseteq(f_E)$ after inverting $p$, and
integrally under an additional image hypothesis.
The foundational contribution of Skinner and Urban \cite{SU} is the complementary
bound on the Selmer group. In the cyclotomic formulation the direction is
\[
                        (f_E)\subseteq(\LE).
\]
\newpage
\pdfbookmark[3]{The Skinner--Urban construction and its applications}{construction}
\noindent\textbf{\color{ink}The Skinner--Urban construction.}\enspace
The 2014 proof of Skinner and Urban centers on the Eisenstein ideal for
$\mathrm{GU}(2,2)$ attached to an imaginary quadratic field.
On the automorphic side they construct a family of Eisenstein series whose
singular Fourier coefficients are divisible by a $p$-adic $L$-function.
On the Galois side they use congruences with cusp forms to construct Selmer
classes. The Eisenstein ideal connects these two steps and gives the lower
bound on the characteristic divisor \cite[\S\S1.3--1.4]{SU}.
The bound is first obtained in three variables, one for a Hida family and
two for the cyclotomic and anticyclotomic characters. Specialization and
comparison with Kato's bound give the one-variable theorem.

More precisely, suppose that $E[p]$ is irreducible and is ramified at a prime
$q\ne p$ with $q\parallel N$. Skinner and Urban obtain equality over
$\Lambda[1/p]$ and, if the action on $T_pE$ is surjective, over $\Lambda$.
See \cite[Theorem~1 and \S1.2]{SU} and Theorems~3.6.1 and~3.6.9 of the
authors' version for the three-variable and elliptic-curve statements,
respectively. In particular, their Corollary~3.6.10 gives the integral
result for semistable curves at good ordinary primes $p\ge11$.
Their Theorem~2(a) also gives the $p$-part of the classical BSD formula
when $L(E,1)\ne0$ under its stated ramification and surjectivity hypotheses.
The ramification condition and the image condition play different roles.
The former enters the proof of the complementary bound. The latter enters
the integral use of the Euler system.

\history{Two developments of the Skinner--Urban argument}
Wan \cite{Wan} extended the Eisenstein congruence method to Hilbert modular forms
and introduced a base change argument to address the ramification condition.
Burungale, Castella and Skinner \cite{BCS} used Wan's divisibility over a quartic
CM field and avoided the integral comparison of automorphic periods in the
original base change argument \cite[Remark~1.1.3(ii)]{BCS}. They obtained
rational equality for $p\ge5$ and an integral inclusion for a product of four
quadratic twists. Xu \cite[Theorem~5.7 and Proposition~5.8]{Xu} treated the
corresponding problem for ordinary modular forms of even weight with trivial
nebentype. A related approach through deformation of modular motives is due to
Fouquet and Wan \cite[Theorem~1.1]{FoW}, under residual and local hypotheses
including a ramified Steinberg prime.

Yan and Zhu \cite{YZ} returned directly to the Eisenstein congruences of
Skinner and Urban. Their argument uses \cite[Theorem~7.7 and Proposition~13.6(1)]{SU}
away from height-one primes extended from the cyclotomic direction.
Passing to the Greenberg formulation by Beilinson--Flach reciprocity and
using Hsieh's anticyclotomic nonvanishing theorem \cite{Hsi} accounts for the
excluded primes. See \cite[Remark~4.5 and \S4.3]{YZ} and
\cite[Proposition~9.18]{BSTW}. This yields the rational equality for every
$p>2$ and the integral two-factor comparison used in \S6.1.
Both product comparisons in this paper therefore depend on the
Skinner--Urban method.

\history{The remaining individual divisibility}
The passage to individual integral equalities in
\cite{BCS,YZ,Xu} uses an image hypothesis of the form
\[
 \text{there is }\tau\in G_{\Q(\mu_{p^\infty})}
 \text{ such that }T_pE/(\tau-1)T_pE\simeq\Zp. \tag{1.2}
\]
See also \cite[p.~187]{Ski}. The product comparisons precede that step.
They imply $\sum_A\Delta_A\le0$, where the sum includes $E$ and the twists
specified in \S6.1. The contribution of the present argument is to prove
$\Delta_A\ge0$ for each factor separately without (1.2). It is this individual
bound on the Euler system side that we obtain by cyclic corestriction.
The product comparisons then force equality for every factor.

\history{CM curves and Eisenstein primes}
For curves with complex multiplication, the elliptic-unit method of Coates
and Wiles \cite{CW} preceded Rubin's proof of the main conjecture \cite{Ru}.
Johnson-Leung and Kings \cite[Theorem~5.2]{JLK} proved the characterwise
imaginary quadratic main conjecture for all primes. Section~6.2 explains the
precise reduction to Rubin's elliptic-curve theorem.

At Eisenstein primes, Greenberg and Vatsal \cite{GV} treated a class of
rational $p$-isogenies by comparing Iwasawa invariants when the two
$\mu$-invariants vanish. W\"uthrich \cite{Wu} established an integral
Euler system divisibility in this setting. Following the anticyclotomic
work of Castella, Grossi, Lee and Skinner \cite{CGLS}, Castella, Grossi and
Skinner \cite{CGS} obtained the cyclotomic theorem under a local character
condition, allowing positive $\mu$-invariants. Keller and Yin
\cite[Theorem~3.0.10]{KY} removed that local restriction. See also
\cite[Theorem~3.2.1]{LY}. Section~6.3 compares the periods and Selmer groups.
Appendix~A discusses the choice of lattice in this argument.

\subsection{The cyclic corestriction formula}
Put $T=T_pE$ and let $S$ consist of $\infty$, $p$ and the prime divisors of $N$.
For a number field $F$ write $G_{F,S}$ for the Galois group of the maximal
extension of $F$ unramified outside the places above $S$. Write $\Q_j$ for
the layer of degree $p^j$ in $\Q_\infty$ and put
\[
 H^i_{\Iw}(F,S,T)=\varprojlim_j H^i(G_{F\Q_j,S},T)
\]
with corestriction as transition map. We take $F$ linearly disjoint from
$\Q_\infty$ and enlarge $S$ at primes ramifying in $F$. Assume for now that
$E[p]$ is irreducible. Set
\[
 H=H^1_{\Iw}(\Q,S,T)_{(p)},\qquad Y=H^2_{\Iw}(\Q,S,T)_{(p)},\qquad
 b_0=\length_D Y.
\]
By \itemref{3.2}{Proposition~3.2}, $H$ is free of rank one over $D$ and $b_0$ is finite.
For $\ell\notin S$ and $1\le n\le v_p(\ell-1)$ let $F_{\ell,n}$ be the
unique subfield of $\Q(\mu_\ell)$ of degree $p^n$. Put $S_\ell=S\cup\{\ell\}$
and let $\mathcal N_{\ell,n}$ be the image of
\[
 H^1_{\Iw}(F_{\ell,n},S_\ell,T)_{(p)}
 \xrightarrow{\ \operatorname{cor}\ } H^1_{\Iw}(\Q,S_\ell,T)_{(p)}
 \xrightarrow{\ \sim\ } H. \tag{1.3}
\]
The second arrow is the inverse of inflation, as explained in \S3.3.

\begin{result}{Theorem C}\hypertarget{statement.C}{}
Assume $E[p]$ is irreducible. For every such pair $(\ell,n)$ one has
\[
                  p^{\min(n,b_0)}H\subseteq\mathcal N_{\ell,n}.
\]
For each $m\ge1$ there are infinitely many primes $\ell\notin S$ with
$\ell\equiv1\bmod p^m$ for which
\[
 \mathcal N_{\ell,n}=p^{\min(n,b_0)}H\qquad(1\le n\le m). \tag{1.4}
\]
\end{result}
\noindent
Thus the maximum length of $H/\mathcal N_{\ell,n}$ for fixed $n$ is
$\min(n,b_0)$. One prime realizes the maximum simultaneously for all
subextensions of $F_{\ell,m}$ of positive depth. In particular,
\[
 \bigcap_{\ell,n}\mathcal N_{\ell,n}=\Fitt_D^0(Y)H=p^{b_0}H. \tag{1.5}
\]

\subsection{Outline of the argument}
A minimal complex at $(p)$ has a differential with $h$ rows and $h+1$ columns,
where $h=\dim_{D/pD}(Y/pY)$. Over a cyclic extension this is a matrix over
$D[G]$, where $G=\Gal(F_{\ell,n}/\Q)$. For a generator $\delta$ of $G$, the
coefficient of $u=\delta-1$ modulo $p$ controls a family of normalized maximal
minors. Section~2 gives an open condition on that coefficient which forces
the optimal image in (1.4). Section~3 relates augmentation of cycles to
corestriction.

The first-order map in \S4 is a cup product, as in the generalized Bockstein
formalism of \cite[Theorem~2.2.4 and Proposition~2.3.3]{LLSWW}. To arrange the
open condition at a single prime, we adapt the scalar cochains and commutator
calculation of OpenAI \cite[\S4, especially Lemmas~4.3, 4.5 and~4.6]{OAI}.
Over the residue field $\Fp((t))$ the opposite cyclotomic twists of $E[p]$
are nonisomorphic. Simultaneous evaluations contain a grid over an infinite
subring. Zariski density then allows one Frobenius element to meet the
required open condition.

In \S5 a smoothed Kato class belongs to the image of (1.3) with the required
normalization at $(p)$. Choosing $n\ge\max(1,b_0)$ gives $\Delta_E\ge0$.
Section~6 combines this with the product comparisons to prove \itemref{B}{Theorem~B},
then applies the algebraic leading-term formula to prove \itemref{A}{Theorem~A}.

\section{Augmentation of a kernel over a cyclic group ring}

We first isolate the commutative algebra behind \itemref{C}{Theorem~C}. In this section $D$ is a discrete valuation ring of characteristic zero with uniformizer $p$ and residue field $k$. Let $G$ be cyclic of order $p^n$, with $n\geq 1$, and fix a generator $\delta$. Put
\[
 S_0=D[u]_{(p,u)},\qquad \mathfrak m=(p,u),\qquad
 q_n=(1+u)^{p^n}-1,\qquad R=D[G]\simeq S_0/(q_n).
\]
Indeed, $D[u]/(q_n)$ is finite over $D$ and has local special fibre $k[u]/(u^{p^n})$, so localization at $(p,u)$ leaves the quotient unchanged. The augmentation $\operatorname{aug}\colon R\to D$ sends $u=\delta-1$ to zero.

Fix $h\geq1$ and integers $1\leq a_1\leq\cdots\leq a_h$. Write
\[
 s_0=0,\qquad s_i=\sum_{j=1}^i a_j,\qquad b_0=s_h,\qquad
 B_0=\bigl[\,\operatorname{diag}(p^{a_1},\ldots,p^{a_h})\mid 0\,\bigr].
\]
For $B_R\in\operatorname{Mat}_{h,h+1}(R)$ with $\operatorname{aug}(B_R)=B_0$, set
\[
 L(B_R)=\operatorname{im}\bigl(\ker_R B_R\xrightarrow{\operatorname{aug}}\ker_D B_0\bigr).
\]
Choose a polynomial lift $B(u)$ of $B_R$. Its constant term is $B_0$. Since $q_n\in\mathfrak m^2$, the matrix $\dot B=[u]B(u)\bmod p$ is independent of the lift.

\begin{result}{Proposition 2.1}\hypertarget{statement.2.1}{}
For every such matrix one has
\begin{equation}
 L(B_R)\supseteq p^{\min(n,b_0)}\ker_D B_0. \tag{2.1}
\end{equation}
There is a nonempty Zariski open subset $\mathcal U\subseteq\operatorname{Mat}_{h,h+1}(k)$, stable under multiplication by $k^\times$ and depending only on $(a_1,\ldots,a_h)$, such that equality holds in (2.1) whenever $\dot B\in\mathcal U$. The same open subset works for every $n\geq1$.
\end{result}

\subsection{Normalized maximal minors}
For an $h\times(h+1)$ matrix $B$, let $d(B)$ be the column whose $i$th entry is $(-1)^{i-1}$ times the determinant obtained by deleting column $i$. Then $Bd(B)=0$. Write $I_h(B)$ for the ideal generated by the entries of $d(B)$.

\begin{result}{Lemma 2.2}\hypertarget{statement.2.2}{}
There is an open subset $\mathcal U$ as in \itemref{2.1}{Proposition~2.1} such that every polynomial lift $B$ with $\dot B\in\mathcal U$ satisfies
\begin{align}
 I_h(B)S_0&=(p^{s_h},p^{s_{h-1}}u,\ldots,p^{s_1}u^{h-1},u^h)
                 \supseteq\mathfrak m^{b_0}, \tag{2.2}\\
 \ker_{S_0}B&=S_0d(B). \tag{2.3}
\end{align}
\end{result}

\begin{proof}
For $0\leq j\leq h$ define
\[
 w_j=p^{-s_{h-j}}[u^j]d(B).
\]
In a determinant term of degree $j$, at least $h-j$ rows contribute their constant entries. Since the $a_i$ are ordered, the product of these entries is divisible by $p^{s_{h-j}}$. Thus $w_j$ has entries in $D$. If some row contributes degree at least two, at least $h-j+1$ rows contribute their constant entries. Every $a_i$ is positive, so this term vanishes in $\bar w_j=w_j\bmod p$. Consequently the entries of $\bar w_j$ are homogeneous polynomials of degree $j$ in the entries of $\dot B$.

Define $\mathcal U$ by the nonvanishing of $\det(\bar w_0,\ldots,\bar w_h)$. Homogeneity gives scalar invariance. For nonemptiness take $B=B_0+u[\,0\mid\mathrm{Id}_h\,]$. Deleting column $i$ gives determinant $p^{s_{i-1}}u^{h-i+1}$. The normalized columns therefore form an anti-diagonal matrix with entries $\pm1$ on the anti-diagonal.

For any $B$ as in the assertion, a polynomial column $w(u)$ gives the factorization
\[
 d(B)=\bigl[\,w_0,\ldots,w_{h-1},w_h+uw(u)\,\bigr]
       (p^{s_h},p^{s_{h-1}}u,\ldots,p^{s_1}u^{h-1},u^h)^{\mathrm t}.
\]
The matrix in brackets is invertible over $S_0$ by the definition of $\mathcal U$. This proves the ideal equality. For $0\leq j\leq h$ we have $s_{h-j}\leq b_0-j$, and for $h<j\leq b_0$ we have $u^h\mid u^j$. Hence the ideal contains $p^{b_0-j}u^j$ for all $0\leq j\leq b_0$.

Finally, $S_0$ is a unique factorization domain. The entries of $d(B)$ have no common irreducible divisor since their ideal contains both $p^{b_0}$ and $u^h$. Over the fraction field, the kernel is one-dimensional and generated by $d(B)$. If a scalar multiple of $d(B)$ lies in $S_0^{h+1}$, the denominator of the scalar in lowest terms must divide every entry. The denominator is therefore a unit, proving (2.3).
\end{proof}

\begin{result}{Example 2.3}\hypertarget{statement.2.3}{}\normalfont
For elementary divisors $p^{a_1},p^{a_2}$ with $a_1\leq a_2$, the test matrix and its cofactor column are
\[
 \begin{pmatrix} p^{a_1}&u&0\\0&p^{a_2}&u\end{pmatrix},
 \qquad (u^2,-p^{a_1}u,p^{a_1+a_2})^{\mathrm t}.
\]
Normalizing the three coefficients separately retains the sum $a_1+a_2$ at augmentation even when $a_1<a_2$.
\end{result}

\subsection{Lifting a cycle}

\begin{proof}[Proof of Proposition~2.1]
Let $e_{h+1}$ be the last standard basis vector, so that $\ker_D B_0=De_{h+1}$. Two elements of $\ker_R B_R$ are
\[
 d(B_R)\qquad\text{and}\qquad
 \biggl(\sum_{\sigma\in G}\sigma\biggr)e_{h+1}.
\]
Indeed, the group sum annihilates the augmentation ideal, and the last column of $B_R$ has augmentation zero. The two cycles augment to $\pm p^{b_0}e_{h+1}$ and $p^ne_{h+1}$, respectively. This proves (2.1).

Now suppose $\dot B\in\mathcal U$ and take $x_R\in\ker_R B_R$. Lift $x_R$ to $x\in S_0^{h+1}$, so $Bx=q_ny$ for some $y\in S_0^h$. Write $q_n=u\nu_n$. Then
\[
 \nu_n=\sum_{j=1}^{p^n}\binom{p^n}{j}u^{j-1}\in\mathfrak m^n,
\]
because $v_p\binom{p^n}{j}\geq n-v_p(j)$ and $j-1\geq v_p(j)$. Set $e=\max(0,b_0-n)$. By (2.2),
\[
 p^e\nu_n\in\mathfrak m^{b_0}\subseteq I_h(B)S_0.
\]
The adjugate identity shows that each maximal minor annihilates $\coker B$. We may therefore choose $z\in S_0^{h+1}$ with $Bz=p^e\nu_n y$. It follows that
\[
 B(p^ex-uz)=0\qquad\text{over }S_0.
\]
The correction $uz$ vanishes at $u=0$. Applying (2.3) and then evaluating at zero gives $p^ex(0)\in p^{b_0}De_{h+1}$. Thus $x(0)\in p^{b_0-e}De_{h+1}$, and $b_0-e=\min(n,b_0)$.
\end{proof}

\begin{result}{Remark 2.4}\hypertarget{statement.2.4}{}\normalfont
The cofactor column generates the kernel over $S_0$ in (2.3). Over the quotient $R$, the group sum supplies a cycle that enlarges the augmentation image when $n<b_0$. The correction in the proof accounts for this difference.
\end{result}

\section{Cyclotomic cohomology at the prime \texorpdfstring{$(p)$}{(p)}}

Until \S6 we assume that $E[p]$ is irreducible. It is then absolutely irreducible. Indeed, a stable line after scalar extension would be an eigenline of complex conjugation. Since $p$ is odd and complex conjugation has determinant $-1$, its two eigenlines are already defined over $\Fp$.

\subsection{Coefficients and duality}
Let $\Psi\colon G_{\Q,S}\to\Gamma\hookrightarrow\Lambda^\times$ be the tautological character and put
\[
 \mathbb T=T\otimes_{\Zp}\Lambda(\Psi^{-1}),\qquad
 C=\mathrm R\Gamma(G_{\Q,S},\mathbb T)\otimes_\Lambda D,\qquad
 k=D/pD=\Fp((t)).
\]
The action on the second tensor factor is through $\Psi^{-1}$. Shapiro's lemma and passage to inverse limits identify $H^1(C)=H$ and $H^2(C)=Y$. We form continuous cochain complexes over the compact coefficient rings and then localize. We use perfection and derived base change as in \cite[Proposition~1.6.5(2)--(3)]{FK}. The global and finite local Galois groups in question have finite $p$-cohomological dimension and finite cohomology on finite $p$-primary modules. At the real place we use the Tate complex, which is acyclic.

Put $A=\Fp[[t]]$. Let $\bar\Psi$ and $\rho$ denote the reductions of $\Psi$ and of the action on $T$, respectively. The residual representation and its Tate dual over $k$ are
\[
 M=E[p]\otimes_{\Fp}k(\bar\Psi^{-1}),\qquad
 M'=M^*(1)\simeq E[p]\otimes_{\Fp}k(\bar\Psi),
\]
where $*$ denotes linear duality and the last identification uses the Weil pairing. Write $M_A,M'_A$ for the corresponding $A$-lattices. For example,
\[
 C\otimes_D^{\mathrm L} k\simeq \mathrm R\Gamma(G_{\Q,S},M_A)[1/t].
\]
We may also compute these complexes using continuous cochains for the $t$-adic topology on $k$. For any profinite group $J_0$, the image of a continuous map $J_0^i\to M$ is compact and hence contained in $t^{-a}M_A$ for some $a$. Thus $C^i(J_0,M_A)[1/t]=C^i(J_0,M)$, and likewise for $M'$.

The compactly supported cup product induces a perfect duality
\begin{equation}
 \mathrm R\Gamma(G_{\Q,S},M_A)\simeq
 \mathrm R\operatorname{Hom}_A\bigl(\mathrm R\Gamma_c(G_{\Q,S},M'_A),A\bigr)[-3].
 \tag{3.1}
\end{equation}
For the cochain formalism see \cite[\S\S5.3--5.4]{Ne}. The invariant map for $A(1)$ is obtained coefficientwise from the one for $\mu_p$. The morphism of perfect complexes in (3.1) reduces modulo $t$ to finite Poitou--Tate duality. Its cone thus vanishes by derived Nakayama. Local duality has shift $-2$. We may now invert $t$ in both pairings.

\begin{result}{Lemma 3.1}\hypertarget{statement.3.1}{}
For every finite $v\ne p$ the local complexes of $M$ and $M'$ are acyclic. At $v=p$, the groups in degrees zero and two vanish for both representations and for their ordinary subquotients. The same vanishings hold for the corresponding complexes over $D$.
\end{result}

\begin{proof}
For an integer $a>1$ prime to $p$, write $[a]\in\Gamma$ for its projection to the pro-$p$ factor of $\Zp^\times$. Then $[a]=\gamma^c$ for some nonzero $c\in\Zp$, since $a$ is not a root of unity. In $A$ the first nonconstant term of $(1+t)^c$ has degree $p^{v_p(c)}$. In particular $[a]$ has infinite order in $A^\times$.

At $v\ne p$, choose a positive power of a Frobenius lift acting trivially on $E[p]$. On $M$ and $M'$ this power acts by nontrivial scalars. Thus the invariant spaces vanish, and local duality gives vanishing in degree two. The local Euler characteristic then gives vanishing in degree one.

At $p$ the image of inertia in $\Gamma$ is infinite, and $\ker\rho$ has finite index. We may therefore take an inertia element in $\ker\rho$ whose image in $\Gamma$ has infinite order. The same argument applies to invariants and dual invariants, including those of the ordinary subquotients. Finally take minimal free models of the localized perfect complexes over $D$. The ranks of their terms equal the dimensions of the corresponding cohomology groups of the derived closed fibre.
\end{proof}

\subsection{The ordinary exact sequence}
Write $0\to T^+\to T\to T^-\to0$ for the ordinary filtration, with $T^-$ unramified of rank one. Set $\mathbb T^\pm=T^\pm\otimes_{\Zp}\Lambda(\Psi^{-1})$ and
\[
 W=\bigl(H^1(\Qp,\mathbb T)\big/
 \operatorname{im}\bigl(H^1(\Qp,\mathbb T^+)\to H^1(\Qp,\mathbb T)\bigr)\bigr)_{(p)}.
\]

\begin{result}{Proposition 3.2}\hypertarget{statement.3.2}{}
Both $H$ and $W$ are free of rank one over $D$, the module $Y$ has finite length, and there is an exact sequence
\begin{equation}
 0\longrightarrow H\xrightarrow{\operatorname{loc}_p} W
 \longrightarrow (X_E)_{(p)}\longrightarrow Y\longrightarrow0. \tag{3.2}
\end{equation}
\end{result}

\begin{proof}
By \itemref{3.1}{Lemma~3.1} the localized complex of $\mathbb T^-$ at $p$ has cohomology only in degree one. This cohomology is $W$ by the vanishing in degree two for $\mathbb T^+$. The local Euler characteristic of the residual rank-one quotient is $-1$, so the minimal model consists of a single copy of $D$ in degree one.

To identify the middle terms of (3.2), put $L=\Q_j$ and let $S_f(L)$ be the set of finite places of $L$ above $S$. Write
\[
 Q_j^{\mathrm{loc}}=\bigoplus_{w\in S_f(L)}H^1(L_w,T)/H_f^1(L_w,T),\qquad
 P_j^2=\bigoplus_{w\in S_f(L)}H^2(L_w,T),
\]
where $H_f^1$ denotes the orthogonal complement of the local Kummer image for $E[p^\infty]$ under Tate duality. Poitou--Tate duality gives the exact sequence
\[
 H^1(G_{L,S},T)\longrightarrow Q_j^{\mathrm{loc}}
 \longrightarrow\Sel_{p^\infty}(E/L)^\vee
 \longrightarrow H^2(G_{L,S},T)\longrightarrow P_j^2.
\]
See also \cite[(17.13.1)--(17.13.4)]{Ka}. Corestriction on compact cohomology is adjoint to restriction on discrete cohomology. Inverse limits preserve exactness here by compactness. The middle term becomes $X_E$ with the contragredient action. By \itemref{3.1}{Lemma~3.1} the limit of $P_j^2$ and all summands away from $p$ in the limit of $Q_j^{\mathrm{loc}}$ vanish over $D$.

It remains to identify the quotient at $p$. Put $A^\pm=T^\pm\otimes_{\Zp}(\Qp/\Zp)$. The local cyclotomic tower is a totally ramified $\Zp$-extension, so the local Kummer image over $\Q_{\infty,p}$ is the image of $H^1(\Q_{\infty,p},A^+)$ by \cite[Proposition~2.4]{Gr}. Equivalently, one can test the image in $A^-$ on inertia, since
\[
 H^1_{\mathrm{ur}}(\Q_{\infty,p},A^-)
  =A^-/(\mathrm{Fr}_p-1)A^-=0
\]
by divisibility and $\alpha\ne1$. The Weil pairing identifies $T$ with $T^*(1)$ and pairs $T^-$ perfectly with $A^+$ in Tate duality. Passing to the limits in these local pairings identifies the annihilator of the Kummer image in $H^1(\Qp,\mathbb T)$ with the kernel of the map to $H^1(\Qp,\mathbb T^-)$, namely the image from $\mathbb T^+$. Thus the localized limit of $Q_j^{\mathrm{loc}}$ is $W$. This proves exactness at $W$, $(X_E)_{(p)}$ and $Y$.

Kato's torsion theorem implies that $Y$ has finite length. Since $H^0(G_{\Q,S},M)=0$, the cohomology sequence for multiplication by $p$ on $C$ gives $H[p]=0$. The global Euler characteristic is $-1$, since complex conjugation has a one-dimensional negative eigenspace. Thus $H$ is free of rank one. Its image in $W$ has rank one because the cokernel embeds in $(X_E)_{(p)}$. The kernel is torsion and hence zero.
\end{proof}

\subsection{Changing the set of primes}
Let $G=\Gal(F_{\ell,n}/\Q)$ and $R=D[G]$ as in \S2. The fields $F_{\ell,n}$ and $\Q_\infty$ are disjoint by ramification at $\ell$. Write $\Psi_{\ell,n}$ for the natural map to $\Gamma\times G$ and set
\[
 C_{\ell,n}=\mathrm R\Gamma\bigl(G_{\Q,S_\ell},
 T\otimes_{\Zp}\Lambda[G](\Psi_{\ell,n}^{-1})\bigr)\otimes_\Lambda D.
\]
There is a canonical comparison
\begin{equation}
 C_{\ell,n}\otimes_R^{\mathrm L}D
 \simeq\mathrm R\Gamma(G_{\Q,S_\ell},\mathbb T)\otimes_\Lambda D
 \xleftarrow{\ \sim\ } C. \tag{3.3}
\end{equation}
The first identification follows by derived base change over $\Lambda[G]$ and localization. For the second, the change of support at $\ell$ is measured by the residue complex $\mathrm R\Gamma(\F_\ell,\mathbb T(-1))[-1]$. Frobenius minus one on $\mathbb T(-1)$ becomes invertible over $D$ by the argument of \itemref{3.1}{Lemma~3.1}, taking a power that also kills the residual Tate twist. The residue complex is therefore acyclic over $D$.

Under Shapiro's lemma the map induced by augmentation on cohomology is corestriction, as in \cite[\S5]{Kt}. At finite level the map on induced modules sums over the cosets, and these maps commute with the transition maps. In particular there is no division by $p^n$. The comparison (3.3) takes place in the derived category. Determining the image on degree-one cycles requires a separate analysis.

\subsection{The matrix at augmentation}
Define two $k$-spaces
\[
 U=H^1(G_{\Q,S},M),\qquad
 V=\ker\biggl(H^1(G_{\Q,S},M')\longrightarrow
          \bigoplus_{v\in S} H^1(\Q_v,M')\biggr).
\]
By \itemref{3.1}{Lemma~3.1} and the Tate convention at infinity, $V=H_c^1(G_{\Q,S},M')$. Hence (3.1) gives $H^2(G_{\Q,S},M)=V^*$. If $h=\dim_k V$, base change and the global Euler characteristic give
\[
 h=\dim_k(Y/pY),\qquad \dim_k U=h+1.
\]
Indeed, the complex has no cohomology above degree two, and reduction of a finite free model preserves its Euler characteristic.

Fix a minimal model of $C$ over $D$. Its Smith form in degrees one and two is
\[
 \bigl[\,D^{h+1}\xrightarrow{B_0}D^h\,\bigr],\qquad
 B_0=\bigl[\,\operatorname{diag}(p^{a_1},\ldots,p^{a_h})\mid 0\,\bigr],
\]
where $1\leq a_1\leq\cdots\leq a_h$ and $\sum_i a_i=b_0$. The chosen bases induce bases of $U$ and $V^*$.

By (3.3) the derived closed fibre of $C_{\ell,n}$ has the same cohomology as $C\otimes_D^{\mathrm L}k$. Cancelling unit entries in a bounded free model over the local ring $R$ gives
\begin{equation}
 \bigl[\,R^{h+1}\xrightarrow{B_R}R^h\,\bigr]. \tag{3.4}
\end{equation}
We may choose bases in (3.4) so that its augmentation is the fixed Smith model under (3.3). Indeed the comparison of the two minimal complexes over $D$ is represented by a chain homotopy equivalence. Modulo $p$ both differentials vanish, so this equivalence is an isomorphism in each degree by Nakayama's lemma. The resulting changes of bases lift from $D$ to $R$.

In these coordinates $\mathcal N_{\ell,n}$ is the image of the natural map
\[
 (\ker_R B_R)_G\longrightarrow \ker_D B_0,\qquad [x_R]\longmapsto\operatorname{aug}(x_R).
\]
Thus $\mathcal N_{\ell,n}=L(B_R)$, whether or not this map is an isomorphism. When $h=0$, the degree-one map is $R\to D$, so $\mathcal N_{\ell,n}=H$ for every pair. Dirichlet's theorem supplies infinitely many primes $\ell\equiv1\bmod p^m$ for each $m$. For $h>0$ the inclusion of \itemref{C}{Theorem~C} follows from \itemref{2.1}{Proposition~2.1}. It remains to choose $\ell$ such that $\dot B$ lies in the open set of \itemref{2.2}{Lemma~2.2}.

\section{The choice of a single auxiliary prime}

Keep the bases of \S3.4 fixed and suppose $h>0$. We express the first derivative over $k=\Fp((t))$ as a matrix of Frobenius evaluations. We then vary these evaluations in a subgroup acting trivially on both residual representations.

\subsection{The first-order twist}
For $\ell\equiv1\bmod p^n$, write the image of $g\in G_{\Q,S_\ell}$ in $G$ as $\delta^{i(g)}$ and put $\lambda_\ell(g)=i(g)\bmod p$. The resulting character $\lambda_\ell\colon G_{\Q,S_\ell}\to\Fp$ is nonzero on inertia at $\ell$. We will take $\ell$ satisfying
\begin{equation}
 \lambda_\ell|_{G_{\Q_v}}=0\quad(v\in S),\qquad
 \det(\rho(\mathrm{Fr}_\ell)-1)\ne0. \tag{4.1}
\end{equation}
We use arithmetic Frobenius. Up to a nonzero scalar, $\lambda_\ell$ depends only on the subfield of degree $p$.

The deformation of $M$ by $1+\varepsilon\lambda_\ell$, with $\varepsilon^2=0$, induces the connecting map
\[
 B_\ell\colon U\longrightarrow V^*,\qquad x\longmapsto [\lambda_\ell\cup x].
\]
Here we use the change of support from $S$ to $S_\ell$. The comparison is compatible with compactly supported duality. Indeed, the additional local complexes for $M$ and $M'$ are acyclic by \itemref{3.1}{Lemma~3.1}. The compact support trace is compatible with extension by zero, as one sees from the sum of local invariants. The duality identification of the target therefore uses the fixed bases of \S3.4.

\begin{result}{Lemma 4.1}\hypertarget{statement.4.1}{}
In the bases of (3.4) one has $\dot B=-B_\ell$.
\end{result}

\begin{proof}
First specialize over $\Lambda[G]$ to the compact ring $A[\varepsilon]/(\varepsilon^2)$ by reducing modulo $p$ and sending $u$ to $\varepsilon$. Then invert $t$. On the minimal model the differential becomes $\varepsilon\dot B$, so the connecting map sends a vector $x$ to $\dot Bx$. On continuous inhomogeneous cochains the inverse tautological twist changes the differential of a lift of the cocycle $x$ by
\[
 (g,g')\longmapsto-\varepsilon\lambda_\ell(g)\,g x(g').
\]
This gives $-\lambda_\ell\cup x$ after identifying $\varepsilon M$ with $M$. Naturality of the connecting map under derived base change proves the assertion.
\end{proof}

\subsection{A scalar primitive}
Write the pairing $\langle\, ,\,\rangle\colon M\times M'\to k(1)$ additively. We use continuous inhomogeneous cochains with differential $\partial$. Fix cocycles $x_i$ representing the chosen basis of $U$ and $y_j$ representing the basis of $V$ dual to the chosen basis of $V^*$.

\begin{result}{Lemma 4.2}\hypertarget{statement.4.2}{}
For each pair $x=x_i$, $y=y_j$, there is a continuous $k(1)$-valued cochain $b_{xy}$ of degree one on $G_{\Q,S}$ such that $\partial b_{xy}=x\cup y$, with the cup product contracted by the pairing. For a Frobenius representative $g$ at a prime satisfying (4.1), put
\begin{equation}
 \begin{aligned}
 D_y(g)&=(M'(g)-1)^{-1}y(g),\\
 Z_g(x,y)&=b_{xy}(g)+\langle x(g),gD_y(g)\rangle.
 \end{aligned} \tag{4.2}
\end{equation}
After identifying $k(1)$ with $k$ by a basis of $\mu_p$, one has
\[
 B_\ell(x)(y)=c'_\ell Z_g(x,y)
\]
for a scalar $c'_\ell\in k^\times$ independent of $x$ and $y$.
\end{result}

\begin{proof}
The restriction of $x\cup y$ to every place in $S$ is exact by the definition of $V$. Localization in degree two for $\mu_p$ is injective. Indeed, by Poitou--Tate duality its kernel is dual to the group of $\Fp$-valued characters of $G_{\Q,S}$ trivial at all places of $S$. Such characters are everywhere unramified over $\Q$ and hence zero. For $A(1)$, the continuous cochain complex is a product of copies of the complex for $\mu_p$ indexed by powers of $t$. Taking products and then inverting $t$ proves injectivity for $k(1)$. This gives the required primitives. Choose them on pairs of basis vectors before varying $\ell$.

Write $y_v=\partial D_v$ for $v\in S_\ell$. At $\ell$, both $M'$ and $y$ are unramified. The endomorphism $M'(g)-1$ is invertible since its determinant on $M'_A$ has nonzero constant term by (4.1). Thus we may take $D_\ell=D_y(g)$.

In the compact support cone use the differential
\[
 (a,(c_v)_v)\longmapsto(\partial a,(a_v-\partial c_v)_v).
\]
The product of $\lambda_\ell\cup x$ with the compactly supported lift of $y$ is represented by
\[
 \bigl(\lambda_\ell\cup x\cup y,\bigl((\lambda_\ell\cup x)_v\cup D_v\bigr)_v\bigr).
\]
Subtract the boundary of $(-\lambda_\ell\cup b_{xy},0)$. The global component vanishes because $\partial(-\lambda_\ell\cup b_{xy})=\lambda_\ell\cup x\cup y$. Condition (4.1) kills the components at the old places. Up to the common sign of the trace, the resulting pairing is
\[
 \operatorname{inv}_\ell\bigl(\lambda_\ell\cup (b_{xy}+x\cup D_\ell)\bigr).
\]
The second factor is a cocycle since $\partial(x\cup D_\ell)=-x\cup y$ locally. It is unramified, with Frobenius value (4.2). Since $\ell\equiv1\bmod p$, Frobenius evaluation identifies the unramified line in $H^1(\Q_\ell,\mu_p)$ with $\mu_p$. Its annihilator in $H^1(\Q_\ell,\Fp)$ is the unramified line by local duality and the cohomological dimension of the residue field. The restriction of $\lambda_\ell$ to inertia is nonzero, so the resulting functional on the unramified line is nonzero. Extending scalars gives the formula with the same factor for all entries.
\end{proof}

\subsection{Simultaneous evaluations}
Let $J=\ker(\rho,\Psi)$ in $G_{\Q,S}$. It fixes $\mu_{p^\infty}$ since $\det\rho$ is the mod-$p$ cyclotomic character and $\Psi$ is the pro-$p$ part. The cocycles $x_i$ and $y_j$ restrict to additive homomorphisms on $J$.

\begin{result}{Lemma 4.3}\hypertarget{statement.4.3}{}
The subset
\[
 \mathcal W=\bigl\{\bigl((x_i(v))_{1\leq i\leq h+1},(y_j(v))_{1\leq j\leq h}\bigr)
     :v\in J\bigr\}\subseteq M^{h+1}\oplus(M')^h
\]
is Zariski dense over $k$.
\end{result}

\begin{proof}
The image of $\ker\rho$ in $\Gamma$ is open. Thus the image of $(\rho,\Psi)$ contains a central element $s=(1,\gamma^{p^a})$ for some $a\geq0$. Put $z=(1+t)^{p^a}$. On $M$ and $M'$ the element $s$ acts by $z^{-1}$ and $z$, respectively. The scalars are distinct and neither is one. The two representations are absolutely simple and nonisomorphic.

For either representation, restriction to $J$ is injective on first cohomology. Indeed a cocycle vanishing on $J$ descends to the quotient, where it satisfies
\[
 (s-1)c(g)=(g-1)c(s).
\]
Since $s-1$ is invertible, $c$ is a coboundary.

The $k$-span of $\mathcal W$ is a subrepresentation because $x_i(\tau v\tau^{-1})=\tau x_i(v)$ for $v\in J$, and similarly for $y_j$. If the span were proper, semisimplicity of the displayed direct sum would give a nonzero equivariant map to $M$ or $M'$ vanishing on that span. By Schur's lemma this would yield a nonzero linear combination within one of the two bases vanishing on $J$, contrary to injectivity. Thus $\mathcal W$ contains a $k$-basis of the ambient space.

The set $\mathcal W$ is additive and stable under $s$ and $s^{-1}$. Their sum acts on the whole direct sum by the single scalar $z+z^{-1}$. In characteristic $p$,
\[
 z+z^{-1}-2=\frac{t^{2p^a}}{1+t^{p^a}}.
\]
The right side has positive $t$-adic valuation, so its powers are distinct. Hence $\Fp[z+z^{-1}]$ is infinite. In the basis just chosen $\mathcal W$ contains all tuples with entries in this subring. A polynomial over $k$ vanishing on all these tuples is zero by induction on the number of variables. This proves density.
\end{proof}

\subsection{Commutators and Frobenius elements}
For $g\in G_{\Q,S}$ such that $M'(g)-1$ is invertible, use (4.2) to form the $h\times(h+1)$ matrix $Z_g$ with $Z_g(x_i,y_j)$ in row $j$, column $i$. The scalar primitive and commutator calculation are adapted from \cite[\S4]{OAI}. The density in \itemref{4.3}{Lemma~4.3} will allow us to meet an open condition with a single prime.

\begin{result}{Proposition 4.4}\hypertarget{statement.4.4}{}
Let $\mathcal O\subseteq\operatorname{Mat}_{h,h+1}(k)$ be a nonempty Zariski open subset stable under multiplication by nonzero scalars. For every $m\geq1$ there are infinitely many primes $\ell\equiv1\bmod p^m$ outside $S$ satisfying (4.1) with $B_\ell\in\mathcal O$.
\end{result}

\begin{proof}
First choose $g$ in the kernel of the full cyclotomic character such that $\rho(g)-1$ is invertible. Otherwise every element of the residual image of that kernel would have determinant one and an eigenvalue one. The image would consist of unipotents, hence would be a normal $p$-group by Cauchy's theorem. Its nonzero fixed space would be stable under $G_{\Q,S}$, forcing that image to act trivially. The representation would then factor through the abelian cyclotomic quotient, contradicting absolute irreducibility in dimension two.

For each finite $q\in S$, the radical $q^{1/p}$ lies in the maximal extension unramified outside $S$. Over the cyclotomic field the action on these radicals is by translations of exponent $p$. Replacing $g$ by $g^p$ thus makes it fix all the radicals. We still have $\det(\rho(g)-1)\ne0$, since in characteristic $p$ one has $\rho(g)^p-1=(\rho(g)-1)^p$.

For $v,w\in J$ put $[v,w]=vwv^{-1}w^{-1}$. The action of $J$ on the radicals factors through an abelian group, so multiplication by $[v,w]$ preserves all the requirements imposed on $g$. We claim that
\begin{equation}
 \begin{aligned}
 Z_{[v,w]g}(x_i,y_j)-Z_g(x_i,y_j)
   &=-\langle x_i(v),y_j(w)\rangle\\
   &\quad+\langle x_i(w),y_j(v)\rangle.
 \end{aligned}\tag{4.3}
\end{equation}
On $J$ the primitive satisfies $b_{xy}(vw)=b_{xy}(v)+b_{xy}(w)-\langle x(v),y(w)\rangle$. Comparing $vw$ with $[v,w]wv$ gives the asserted difference for $b_{xy}$. Indeed $x$ and $y$ vanish on the commutator, which acts trivially on the coefficients, so $b_{xy}([v,w]g)=b_{xy}([v,w])+b_{xy}(g)$. The correction term in (4.2) is unchanged.

For a product of commutators the differences in (4.3) add. On the full vector space of \itemref{4.3}{Lemma~4.3} the right side defines a bilinear matrix-valued map of two tuples. Taking one tuple supported on the $i$th $M$-coordinate and the other on the $j$th $M'$-coordinate gives any multiple of the $(j,i)$ matrix unit. Thus the sum of $h(h+1)$ copies of this map is a surjective polynomial map to $\operatorname{Mat}_{h,h+1}(k)$. The preimage of $\mathcal O-Z_g$ is nonempty and open, and the tuples coming from $J$ are Zariski dense in the domain. Some product of commutators multiplied by $g$ therefore gives an element $g_1$ with $Z_{g_1}\in\mathcal O$.

All the chosen cochains are continuous for the $t$-adic topology. The invertibility of $M'(g_1)-1$ and the nonvanishing conditions defining an open neighbourhood of $Z_{g_1}$ persist on an open coset at $g_1$. Choose an open normal subgroup defining such a coset and fixing $E[p]$, $\mu_{p^m}$ and all the radicals above. Chebotarev's theorem in the corresponding finite quotient gives infinitely many primes outside $S$ with an arithmetic Frobenius representative in this coset. Indeed one may choose a place above each prime to realize the prescribed representative of its conjugacy class. Thus only finite precision on the cochains is required.

Each such $\ell$ is $1$ modulo $p^m$, and every finite $q\in S$ is a $p$th power modulo $\ell$. The character $\lambda_\ell$ is unramified at $q$ and factors through the quotient of $(\Z/\ell\Z)^\times$ by $p$th powers. It therefore vanishes on each old finite decomposition group, and also on the real one since $p$ is odd. \itemref{4.2}{Lemma~4.2} and scalar invariance give $B_\ell\in\mathcal O$.
\end{proof}

\begin{proof}[Proof of Theorem~C]
By \S3.4 it remains to prove equality for $h>0$. Apply \itemref{4.4}{Proposition~4.4} to the open set $\mathcal U$ of \itemref{2.2}{Lemma~2.2} in the fixed Smith bases. For each prime obtained in this way, choose compatible generators of the cyclic quotients of orders $p^n$ for $1\leq n\leq m$. Their logarithms modulo $p$ agree. By \itemref{4.1}{Lemma~4.1} we have $\dot B=-B_\ell\in\mathcal U$ at each level. \itemref{2.1}{Proposition~2.1} proves (1.4) simultaneously at all these levels.

For fixed $n$, taking $m=n$ gives the asserted maximum of $\length_D(H/\mathcal N_{\ell,n})$. Every image contains $p^{b_0}H$, and for $n=\max(1,b_0)$ some image equals $p^{b_0}H$. Since the Smith presentation gives $\Fitt_D^0(Y)=(p^{b_0})$, this also proves (1.5).
\end{proof}

\section{Kato's zeta elements and the individual divisibility}

Assume throughout this section that $E[p]$ is irreducible. To apply
\itemref{C}{Theorem~C} we need a class in the image of corestriction whose local
coordinate generates $\LE D$. We retain the smoothing factors at every
finite level and remove them only after localizing at $(p)$.

\subsection{The local coordinate}

Put $\beta=p/\alpha$. Fix embeddings of $\overline{\Q}$ into
$\mathbb C$ and $\overline{\Q}_p$ and use them to interpret algebraic
$L$-ratios $p$-adically. For a nontrivial finite-order character $\chi$
of $\Gamma$, write $p^m$ for its conductor. Regard $\chi$ as a primitive
Dirichlet character of that conductor and put
\[
 \tau(\chi)=\sum_{a\bmod p^m}\chi(a)\zeta_{p^m}^{\,a},
 \qquad \zeta_{p^m}=\exp(2\pi i/p^m).
\]
Our interpolation convention is
\[
 \chi(\LE)=\frac{\tau(\chi)}{\alpha^m}
              \frac{L(E,\chi^{-1},1)}{\Omega_E},
 \qquad \mathbf{1}(\LE)=(1-\alpha^{-1})^2
              \frac{L(E,1)}{\Omega_E}.
 \tag{5.1}
\]

\begin{result}{Lemma 5.1}\hypertarget{statement.5.1}{}
The ordinary Coleman map attached to $\omega_E$ induces a $D$-linear
isomorphism
\[
 \operatorname{Col}\colon W\xrightarrow{\ \sim\ }D.
\]
\end{result}
\begin{proof}
In the notation of \cite[\S17.5]{Ka} the weight-two lattice is
$T_{\mathrm{Ka}}=T_pE(-1)$. A minimal N\'eron differential generates
the cotangent lattice of the N\'eron model over $\Zp$, so it is good
for $T_{\mathrm{Ka}}$ in Kato's sense. Proposition~17.11 of \cite{Ka}
gives an injection of the ordinary local quotient for $T_{\mathrm{Ka}}(2)$
into the Iwasawa algebra of the full cyclotomic extension, with finite
cokernel.

To pass to $T_{\mathrm{Ka}}(1)=T$, apply the cyclotomic twist as in
\cite[(2.9)--(2.12)]{BSTW}. The resulting map is semilinear for the
automorphism sending a group element $g$ to $\chi_{\mathrm{cyc}}(g)^{-1}g$,
where $\chi_{\mathrm{cyc}}$ is the full cyclotomic character. Transporting
the target by the inverse automorphism restores linearity. The twist
permutes the finite-character branches, and projection to the trivial
branch on the source is integral since the finite factor has order
$p-1$. The induced map on the ordinary quotient over $\Gamma$ therefore
still has finite cokernel. Localization at $(p)$ kills this cokernel.
\end{proof}

We record the normalization before localization. The crystalline vector
$\nu$ of \cite[Lemma~6.9]{BKS} satisfies
$\varphi(\nu)=(\alpha/p)\nu$ and $[\omega_E,\nu]=1$.
At the critical twist, \cite[Theorem~16.4(i)]{Ka} and
\cite[(6.3.2)]{BKS} give the multiplier on the unnormalized
$\chi^{-1}$-weighted sum of dual exponentials as
\[
 \frac{p^m}{\alpha^m\tau(\chi^{-1})}
     =\frac{\tau(\chi)}{\alpha^m}.
\]
Indeed $\chi$ is even, so $\tau(\chi)\tau(\chi^{-1})=p^m$.
Lifting a class to the full tower by $(p-1)^{-1}\operatorname{res}$
introduces a denominator that cancels in the sum over the finite
factor. Write $P_q(q^{-s})=L_q(E,s)^{-1}$. At the trivial character
the multiplier is $(1-\alpha^{-1})/(1-\beta^{-1})$.
Multiplication by the omitted factor
$P_p(p^{-1})=(1-\alpha^{-1})(1-\beta^{-1})$
gives the square in (5.1).

\subsection{Fixed support in the norm relation}

Fix a pair $(\ell,n)$ as in \itemref{C}{Theorem~C} and choose $c,d>1$ congruent
to $1$ modulo $N$ with $(cd,6pN\ell)=1$. Use the modular
parametrization and the Manin symbol indexed by $\xi$ of
\cite[\S2.1]{BKS}. We choose the identification of the modular
lattice with $T$ and the symbol so that the real period $\Omega_\xi$
satisfies
\[
 \Omega_\xi/\Omega_E\in\Zp^\times.
 \tag{5.2}
\]
Indeed the stable lattices are homothetic. After scaling by a power of
$p$, the inclusion into $T$ has nonzero reduction, which is surjective
by irreducibility. Nakayama's lemma then gives equality. Use the same
scaling in the Betti and \'etale realizations. The plus projection of
the chosen symbol generates the plus Betti lattice over $\Z_{(p)}$
by \cite[(2.1.1)--(2.1.4), Remark~2.3]{BKS}. The ratio of the full
real period to the connected one is $1$ or $2$, a unit for odd $p$.

For $M=p^{j+1}$ or $\ell p^{j+1}$, $j\geq 0$, write
$z_M={}_{c,d}z_M(\xi,S_\ell)$ for the integral smoothed element of
\cite[\S2.1]{BKS}. In \cite[(8.1.3)]{Ka} the weight is two,
$r_{\mathrm{Ka}}=r'_{\mathrm{Ka}}=1$, and the omitted finite primes
are $S_\ell\setminus\{\infty\}$. In particular, $\ell$ remains in the
omitted set when $M$ is a power of $p$. Define
\[
 \begin{aligned}
 z_{\ell,n,j}
   &=\operatorname{cor}_{\Q(\mu_{\ell p^{j+1}})/F_{\ell,n}\Q_j}
                        (z_{\ell p^{j+1}}),\\
 z_j^{\mathrm{cyc}}
   &=\operatorname{cor}_{\Q(\mu_{p^{j+1}})/\Q_j}
                        (z_{p^{j+1}}).
 \end{aligned}
\]
The dependence of $z_j^{\mathrm{cyc}}$ on $c,d,\xi,S_\ell$ is implicit.

\begin{result}{Lemma 5.2}\hypertarget{statement.5.2}{}
The classes $z_j^{\mathrm{cyc}}$ are compatible under corestriction.
Their image $z^{\mathrm{cyc}}$ in $H$ satisfies
\[
 z^{\mathrm{cyc}}\in\mathcal N_{\ell,n},
 \qquad
 D\operatorname{Col}(\operatorname{loc}_p z^{\mathrm{cyc}})=\LE D.
\]
\end{result}
\begin{proof}
In \cite[Proposition~8.12]{Ka} the Euler product runs over the
difference of the omitted sets. It is empty both in the transition
from $j+1$ to $j$ and in the passage from $\ell p^{j+1}$ to $p^{j+1}$.
Thus both families are compatible in $j$, and transitivity gives
\[
 \operatorname{cor}_{F_{\ell,n}\Q_j/\Q_j}(z_{\ell,n,j})
   =z_j^{\mathrm{cyc}}.
\]
Taking inverse limits and applying (1.3) gives the first assertion.
No division by the degree of the tame extension occurs.

For the second assertion, first work over the cyclotomic tower before
localization, using the same notation for the compatible class.
Kato's reciprocity law \cite[Theorem~16.6]{Ka} in the smoothed form
of \cite[(6.3.3), Theorem~6.10]{BKS} gives
\[
 \operatorname{Col}(\operatorname{loc}_p z^{\mathrm{cyc}})
    =cd(c-[c])(d-[d])\,L_{S_\ell,p}.
 \tag{5.3}
\]
Comparing \cite[\S6.1]{BKS} with (5.1) gives
\[
 L_{S_\ell,p}=\frac{\Omega_E}{\Omega_\xi}
          \prod_{q\mid N\ell} P_q(q^{-1}[q]^{-1})\,\LE.
 \tag{5.4}
\]
At a nontrivial finite character the product removes the indicated
Euler factors, since $\chi([q]^{-1})=\chi(q)^{-1}$. At the trivial
character the factor at $p$ was accounted for in \S5.1. To justify
the comparison one may first multiply both sides of (5.4) by the
smoothing factor in (5.3). Both sides are then bounded measures by
\itemref{5.1}{Lemma~5.1} and its proof, and the finite characters determine them
on every finite quotient by Fourier inversion. The common nonzero
factor cancels in $\Qp[[t]]$.

We now pass to $D$. For $a>1$ prime to $p$, the reduction of $[a]$
is nonconstant by the proof of \itemref{3.1}{Lemma~3.1}. It is therefore transcendental
over $\Fp$ in $k=\Fp((t))$, since an element algebraic over $\Fp$
is fixed by some power of Frobenius. Each Euler polynomial has
coefficients in $\Zp$ and constant term one, so its value at
$q^{-1}[q]^{-1}$ has nonzero reduction in $k$. The same holds for
$c-[c]$ and $d-[d]$. All these elements are units in $D$, regardless
of their values at $t=0$. Together with (5.2)--(5.4) this gives the
equality of ideals.
\end{proof}

\subsection{The length comparison}

\begin{result}{Proposition 5.3}\hypertarget{statement.5.3}{}
Let $p$ be an odd prime of good ordinary reduction for $E/\Q$.
If $E[p]$ is irreducible, then
\[
 \mu(\LE)\geq\mu(f_E).
\]
\end{result}
\begin{proof}
Take $n\geq\max(1,b_0)$ and use \itemref{C}{Theorem~C} with $m=n$ to choose
$\ell$ with $\mathcal N_{\ell,n}=p^{b_0}H$. By \itemref{5.2}{Lemma~5.2},
$z^{\mathrm{cyc}}\in p^{b_0}H$. Its localization is nonzero by
the same lemma, (5.1) and Rohrlich's nonvanishing theorem
\cite{Roh}, as recalled in \cite[Theorem~13.5(2)]{Ka}. Quotienting the first two modules of
(3.2) by the class and its localization gives an exact sequence
\[
 0\longrightarrow H/Dz^{\mathrm{cyc}}
   \longrightarrow W/D\operatorname{loc}_p z^{\mathrm{cyc}}
   \longrightarrow (X_E)_{(p)}\longrightarrow Y\longrightarrow 0.
\]
The second module has length $\mu(\LE)$ by Lemmas~5.1 and~5.2.
The third has length $\mu(f_E)$ by definition of the characteristic
ideal. Taking lengths and using $\length_D(H/p^{b_0}H)=b_0$ gives
\[
 \Delta_E=\length_D(H/Dz^{\mathrm{cyc}})-b_0
    =\length_D\bigl(p^{b_0}H/Dz^{\mathrm{cyc}}\bigr)\geq 0.
 \tag{5.5}
\]
\end{proof}

\section{The main conjecture and the leading term}
We again allow any elliptic curve $E/\Q$ with good ordinary reduction at
the odd prime $p$. We first isolate the complementary divisibility needed
for non-CM curves with irreducible $E[p]$.

\subsection{Product divisibilities from the Skinner--Urban method}
For a quadratic field $F$ with character $\chi_F$ write $E^F$ for the
quadratic twist. Write $E^{F,K}$ for the twist by $\chi_F\chi_K$.
The next lemma retains the product before imposing (1.2) on an individual
Euler system bound.

\begin{result}{Lemma 6.1}\hypertarget{statement.6.1}{}
Suppose that $E$ is non-CM and $E[p]$ is irreducible. There is a list
$\mathcal E$ of quadratic twists, including $E$ itself, for which
\[
              \prod_{A\in\mathcal E}(f_A)
   \subseteq  \prod_{A\in\mathcal E}(\mathcal L_A)
              \qquad\text{in }D. \tag{6.1}
\]
Each curve in the list has good ordinary reduction at $p$ and irreducible
residual representation.
\end{result}
\begin{proof}
We give the two-factor argument for all odd $p$ and then record the
four-factor argument for $p\ge5$.

\emph{Two factors.}
Choose an imaginary quadratic field $K$ in which every prime dividing
$pN$ splits and such that $K\cap\Q(E[p])=\Q$. For example, take
$K=\Q(\sqrt{-q})$ with $q\equiv-1\pmod{8pN}$ prime. Dirichlet's
theorem gives infinitely many such primes, and the finite extension
$\Q(E[p])$ has only finitely many quadratic subfields.
The residual image over $K$ equals that over $\Q$, so the restriction
is still absolutely irreducible.

Take $\mathcal E=(E,E^K)$. The essential input in the proof of
\cite[Theorem~5.2]{YZ} is the two-variable divisibility of
\cite[Theorem~4.2(1)]{YZ}. To make its dependence on Skinner and Urban
explicit, the proof of \cite[Theorem~4.4]{YZ} uses
\cite[Proposition~13.6(1)]{SU} to control the Eisenstein family and
\cite[Theorem~7.7]{SU} to obtain the bound on the characteristic divisor.
At this stage primes extended from the cyclotomic direction are excluded.
The specialization in \cite[Corollary~4.6]{YZ}, the equivalence in
\cite[Theorem~4.7]{YZ} and the vanishing of the anticyclotomic
$\mu$-invariant from \cite[Theorem~B]{Hsi} and
\cite[Proposition~3.14]{YZ} give the full inclusion.

Now \cite[Lemma~5.3]{YZ} compares the product of the two characteristic
ideals with the cyclotomic specialization over $K$. The two-variable
bound places the latter in the specialized analytic ideal, which
factors by \cite[Proposition~3.7]{YZ}. This is the first chain of
inclusions in the proof of \cite[Theorem~5.2]{YZ}. All these steps
are integral, including at $p=3$. The appeal to (1.2) there concerns
the opposite inclusion for the individual factors.

\emph{Four factors.}
For $p\ge5$ there is a second proof through Wan's extension of the
Skinner--Urban method \cite{Wan}. Take the real quadratic field $F$
and imaginary quadratic field $K$ of \cite[Lemma~5.2.3]{BCS}.
Their discriminants are prime to $p$. The two-variable divisibility of
\cite[Proposition~5.2.1]{BCS} gives, upon cyclotomic specialization,
the integral product inclusion \cite[(5.3)]{BCS} for
$\mathcal E=(E,E^K,E^F,E^{F,K})$. This is also the weight-two case
of \cite[Proposition~5.8, (5.8)]{Xu}. The individual reverse inclusions
in \cite[(5.4)]{BCS} are where integrality would require (1.2).

\emph{Normalizations.}
The ordinary local conditions agree after localization by the argument of
\itemref{3.2}{Proposition~3.2}, cf.\ \cite[Lemma~2.2 and Remark~2.3]{YZ}.
The connected period in \cite[Theorem~3.6]{YZ} is
$\Omega_E/\#\pi_0(E(\mathbb R))$ up to sign, with the analogous
identity for each twist. The Gauss sum identity
$\tau(\chi)\tau(\chi^{-1})=p^m$ for even primitive characters of
conductor $p^m$ accounts for the change of convention in (5.1).
Inversion of the group variable preserves $(p)$ and its valuation.
All these changes therefore preserve (6.1).
An unramified quadratic twist at $p$ preserves good ordinary reduction,
and twisting by a character preserves irreducibility.
\end{proof}

\subsection{Complex multiplication}
Suppose that $E$ has complex multiplication by the order
$\mathcal O=\Z+f\mathcal O_K$ in an imaginary quadratic field $K$.
We use Rubin's theorem \cite[Theorem~12.3]{Ru} in the form of
\cite[Theorem~2.3(1)]{KK}. We explain the reduction to a split prime
and the maximal order.

All endomorphisms are defined over $K$, as one sees from the faithful
action on the tangent space. Let $\chi_{\cyc}$ be the full cyclotomic
character. An element $\sigma$ of inertia over $K$ with nontrivial
cyclotomic character has distinct eigenvalues $1$ and
$\chi_{\cyc}(\sigma)$ on $V_pE=T_pE\otimes\Qp$ by ordinarity.
Its centralizer is $\Qp\times\Qp$ and contains $K\otimes\Qp$.
Thus $p$ splits in $K$, so a decomposition group at $p$ lies in $G_K$.
Since $p>2$, we can now choose $\sigma$ with
$\bar\chi_{\cyc}(\sigma)\ne1$. The action
\[
            \mathcal O/p\mathcal O
            \longrightarrow\operatorname{End}_{\Fp}(E[p])
\]
is injective since any endomorphism killing $E[p]$ factors through $[p]$.
The image lies in the split diagonal centralizer of $\sigma$.
If $p\mid f$, the class of $f\theta$ for an integral basis $1,\theta$
of $\mathcal O_K$ would be nonzero of square zero. Hence $p\nmid f$.

For a complex uniformization $E(\mathbb C)=\mathbb C/L$ the subgroup
\[
       \mathcal O_K L/L=\sum_{a\in\mathcal O_K}(fa)E[f]\subseteq E[f]
\]
is Galois stable, since conjugation permutes the endomorphisms $fa$.
The quotient $E_0$ is defined over $\Q$, has endomorphism ring
$\mathcal O_K$ and is related to $E$ by an isogeny of degree prime to $p$.
This isogeny identifies the $p$-primary Selmer groups at every layer.
Composition with its dual shows that the pullback on minimal
differentials at $p$ is a unit. The kernel and cokernel on real points
have order prime to $p$, so $\Omega_{E_0}/\Omega_E$ is a $p$-adic unit.
Thus both ideals in \itemref{B}{Theorem~B} are unchanged.

For $E_0$ the finite residual extension has group
\[
 \Gal(K(E_0[p])/K)\hookrightarrow
  (\mathcal O_K/p\mathcal O_K)^\times\simeq(\Fp^\times)^2.
\]
Its degree is prime to $p$, even when $p=3$. Also $p\nmid\#\mathcal O_K^\times$
since $p$ splits. The characters of this group already meet the
prime-to-$p$ degree condition in the imaginary quadratic main conjecture.
The characterwise result of \cite[Theorem~5.2]{JLK} removes that
restriction. We need no equivariant assertion as in
\cite[Theorem~5.7]{JLK}.

\subsection{Eisenstein primes}
Reducibility of $E[p]$ is equivalent to existence of a rational
$p$-isogeny. Write
\[
 E[p]^{\mathrm{ss}}=\Fp(\phi)\oplus\Fp(\psi),
             \qquad \phi\psi=\bar\chi_{\cyc}.
\]
Castella, Grossi and Skinner \cite[Theorem~A]{CGS} prove the integral
equality when $\phi|_{G_{\Qp}}\notin\{1,\bar\chi_{\cyc}\}$.
For the remaining local pair $\{1,\bar\chi_{\cyc}\}$ we invoke the
cyclotomic theorem of Keller and Yin \cite[Theorem~3.0.10]{KY}.
Its hypotheses allow $p=3$ and $E(\Q)[p]\ne0$.
The statement is also recorded in \cite[Theorem~3.2.1]{LY}.
The auxiliary imaginary quadratic field used in the anticyclotomic
argument imposes no further condition on $E$.

The dual in \cite[p.~41]{KY} is that of the classical $p$-primary
Selmer group over $\Q_\infty$. To compare analytic generators,
let $\iota(\gamma)=\gamma^{-1}$, and let $\Omega_E^+$ be the positive
period of a generator of $H_1(E(\mathbb C),\Z)^+$. By the interpolation
formula in \cite[Theorem~2.1.1]{CGS},
\[
 L_p^{\mathrm{MSD}}(E/\Q)=
   \frac{\Omega_E}{\Omega_E^+}\,\iota(\LE),\qquad
 \frac{\Omega_E}{\Omega_E^+}=\#\pi_0(E(\mathbb R))\in\{1,2\}.
 \tag{6.2}
\]
Indeed $p^m/\tau(\chi)=\tau(\chi^{-1})$ for the nontrivial characters in
(5.1), while both formulas have $(1-\alpha^{-1})^2$ at the trivial
character. The primitive functional equation \cite{MTT} makes
$\iota(\LE)$ and $\LE$ associates. Both periods in (6.2) belong to
the same curve. For a $p$-isogeny the period ratio need not be a unit.
Appendix~A supplements the lattice comparison in the argument of
\cite[\S7.2]{CGS}. The cyclotomic theorem quoted above is the external
input to \itemref{B}{Theorem~B} in this case.

\subsection{Proof of Theorem B}
\begin{proof}
The CM and Eisenstein cases follow from \S\S6.2--6.3. In the remaining
case the rational equality holds by \cite[Theorem~5.2]{YZ}, and for $p\ge5$
also by \cite[Theorem~1.1.2]{BCS} and \cite[Theorem~5.7]{Xu}.
Use the same group-ring convention on both sides. Equivalently, apply
the primitive functional equation \cite{MTT}, which changes the analytic
series under inversion by a sign and a group element. Unique factorization
in $\Lambda$ now gives
\[
                 \LE=p^{\Delta_E}u_E f_E,\qquad u_E\in\Lambda^\times.
\]
In $D$ an inclusion $(a)\subseteq(b)$ of nonzero fractional ideals
means $v_D(a)\ge v_D(b)$. Thus the product bound (6.1) and the individual
bound (5.5) give, respectively,
\[
              \sum_{A\in\mathcal E}\Delta_A\le0,\qquad
              \Delta_A\ge0\quad(A\in\mathcal E).
\]
Every summand vanishes. In particular $\Delta_E=0$, giving the integral
equality.
\end{proof}

\begin{result}{Corollary 6.2}\hypertarget{statement.6.2}{}
Assume $E[p]$ is irreducible. For every pair $(\ell,n)$ and smoothed
class as in \itemref{5.2}{Lemma~5.2},
\[
       Dz^{\cyc}=\bigcap_{\ell',n'}\mathcal N_{\ell',n'}
                   =\Fitt_D^0(Y)H .
\]
\end{result}
\begin{proof}
The first equality of (5.5) comes from the exact sequence and holds for
every such class. Only the last inequality there used the special choice
of $\ell$. \itemref{B}{Theorem~B} therefore gives $\length_D(H/Dz^{\cyc})=b_0$.
The unique submodule of this colength in the free rank-one $D$-module
$H$ is $p^{b_0}H$. Apply (1.5).
\end{proof}

\subsection{Heights and the cyclotomic coordinate}
Use the branch $\log_p p=0$ and the unit-root splitting of de Rham
cohomology. For nontorsion $P$, choose $m>0$ such that $mP$ is
sufficiently close to the identity at $p$ and lies in the identity
component at every bad prime. Write $x(mP)=a/d^2$ in lowest terms,
$d>0$, on a minimal equation. Our convention for the pairing of
\cite[II, \S\S4--5]{MTT} is
\[
      h_p(P,P)=\frac{1}{m^2}\log_p
                 \left(\frac{\sigma_p(mP)^2}{d^2}\right),
\]
where $\sigma_p$ is the ordinary $p$-adic sigma function
\cite{MT91}. This is $2m^{-2}Q_c(mP)$ in the notation of
\cite[(2.1)]{FW}. The factor two comes from polarization. Reversing
the sign of the pairing changes the determinant by $(-1)^r$ and
preserves (1.1).

The regulator in the coordinate $t=\gamma-1$ is
$\Reg_\gamma(E)=b^{-r}\Reg_p(E)$. The algebraic leading-term theorem
of Schneider and Perrin-Riou \cite{Sch,PR}, as formulated in
\cite[Theorem~1.7]{BMS} and \cite[Theorem~6.1]{SW}, gives
$\ord_t f_E\ge r$, with equality precisely when $\Sha(E/\Q)[p^\infty]$
is finite and the cyclotomic height is nondegenerate. In the equality case,
\[
 [t^r]f_E\upeq (1-\alpha^{-1})^2\Reg_\gamma(E)
 \frac{\#\Sha(E/\Q)[p^\infty]\prod_{q\mid N}c_q(E)}
 {(\#E(\Q)_{\tors})^2}. \tag{6.3}
\]
Here $[t^r]$ extracts a coefficient. Since
$\#\widetilde E(\Fp)=(1-\alpha)(1-\beta)$ with
$\beta=p/\alpha\in p\Zp$, the local factor is also
$\#\widetilde E(\Fp)^2$ up to a unit.

\begin{proof}[Proof of Theorem~A]
By \itemref{B}{Theorem~B}, $\LE=u_E f_E$ with $u_E\in\Lambda^\times$.
The substitution $t=\exp(b(s-1))-1$ has nonzero linear coefficient $b$,
so $\ord_{s=1}L_p(E,s)=\ord_t f_E$. The algebraic criterion just recalled
gives both implications of the rank assertion. When the order is $r$,
\[
     \frac{L_p^{(r)}(E,1)}{r!}
      =b^r[t^r]\LE=b^r u_E(0)[t^r]f_E .
\]
The factor $b^r$ cancels the $b^{-r}$ in $\Reg_\gamma(E)$, and
$u_E(0)$ is a $p$-adic unit. Substituting (6.3) gives (1.1).
\end{proof}

\subsection{The valuation of the leading coefficient}
Rational equality alone gives $\LE=p^{\Delta_E}u_E f_E$.
This suffices for the rank criterion but leaves an additive
$\Delta_E$ in the valuation of the leading coefficient. The comparison
at $(p)$ removes exactly this term. Under the equivalent conditions
of \itemref{A}{Theorem~A}, with $v_p(p)=1$,
\[
 \begin{aligned}
 v_p\left(\frac{L_p^{(r)}(E,1)}{r!}\right)
    &=v_p(\Reg_p(E))+2v_p(\#\widetilde E(\Fp))
                 +v_p(\#\Sha(E/\Q)[p^\infty])\\
    &\quad+\sum_{q\mid N}v_p(c_q(E))-2v_p(\#E(\Q)_{\tors}).
 \end{aligned}\tag{6.4}
\]
The Euler term in this valuation is nonzero precisely at anomalous
primes. Passing from the derivative to its Taylor coefficient subtracts
$v_p(r!)$, which matters for $r\ge p$. The characteristic ideal leaves
$u_E(0)$ undetermined.

For example, if $r=0$ and $\Sha(E/\Q)[p^\infty]$ is finite, the empty
height pairing is nondegenerate. Interpolation and (1.1) yield
$L(E,1)\ne0$ and
\[
 \frac{L(E,1)}{\Omega_E}\upeq
   \frac{\#\Sha(E/\Q)[p^\infty]\prod_{q\mid N}c_q(E)}
        {(\#E(\Q)_{\tors})^2}.
\]
The same nonzero factor $(1-\alpha^{-1})^2$ cancels on both sides.
This cancellation is valid even when $p$ divides $\#\widetilde E(\Fp)$.

\appendix
\section{The lattice in the Eisenstein case}

We detail the passage from the anticyclotomic input
\cite[Theorem 3.0.8, (IMC2)]{KY} to the cyclotomic conclusion
\cite[Theorem 3.0.10]{KY} when the local residual characters are
$1$ and $\bar\chi_{\mathrm{cyc}}$. The proof of the latter theorem
refers to \cite[\S7.2]{CGS}. The control arguments there require
vanishing of global $p$-torsion, whereas the reciprocity laws use
W\"uthrich's geometric lattice $T_pE^\bullet$. These requirements
deserve separate attention. For instance, in the isogeny class
$66\mathrm{c}$ at $p=5$, the curve $E^\bullet=66\mathrm{c}1$ has a
rational point of order five \cite[\S2.1]{Wu}.

\subsection{An isogeny and the two reciprocity laws}

Let $K_\infty^+/K$ and $K_\infty^-/K$ be the cyclotomic and
anticyclotomic $\Zp$-extensions of an imaginary quadratic field $K$,
with groups $\Gamma^+$ and $\Gamma^-$. Choose $K$ of odd discriminant
less than $-4$ in which all primes dividing $pN$ split. For example,
take $K=\Q(\sqrt{-q})$ for a sufficiently large prime
$q\equiv-1\pmod{8pN}$. Write $p=v\bar v$. We use the notation of
\cite[\S\S2--4]{CGS}, writing $\eta$ for an anticyclotomic character
to distinguish it from the unit root $\alpha$.

\begin{result}{Lemma A.1}\hypertarget{statement.A.1}{}
There is a $\Q$-isogeny $\lambda:E^\bullet\to B$ of degree $p^d$,
$d\geq 0$, \'etale at $p$, such that $B(K)[p]=0$. On the ordinary
submodule and quotient it induces
\[
 \lambda^+=j^+,\qquad \lambda^-=p^d j^-,\qquad
 j^\pm:T_p^\pm E^\bullet\xrightarrow{\ \sim\ } T_p^\pm B.
\]
If $\lambda^*\omega_B=u\omega_{E^\bullet}$, then $u\in\Zp^\times$.
For the two-variable Perrin-Riou function of
\cite[Definition 2.2.2]{CGS} one has
\[
 L_p^{\mathrm{PR}}(B/K)=p^d u^{-2}L_p^{\mathrm{PR}}(E^\bullet/K).
 \tag{A.1}
\]
\end{result}

\begin{proof}
Starting with $E^\bullet$, quotient successively by a $G_\Q$-stable
line of order $p$ unramified at $p$ whenever one exists. This line
meets the connected line trivially since the latter has inertial
character $\bar\chi_{\mathrm{cyc}}\ne 1$. Its points reduce injectively,
so its closure in the good reduction model is \'etale. Each step
induces an isomorphism on the formal group and has index $p$ on the
\'etale Tate module. The process terminates by finiteness of the
rational isogeny class. A cycle would give a rational endomorphism of
nontrivial $p$-power degree \'etale at $p$, impossible since the
rational endomorphism ring of each curve is $\Z$.

Residual semisimplification is unchanged under isogeny. At the endpoint
the residual extension is nonsplit, with subcharacter locally
$\bar\chi_{\mathrm{cyc}}$ and quotient locally trivial, as in
\cite[(1.18)]{KY}. Indeed, a splitting would supply another unramified
line. In particular $B(\Q)[p]=0$. The space $B(K)[p]$ is stable under
$G_\Q$ and fixed by a decomposition group at $p$ since $p$ splits.
The fixed subspace has dimension at most one by the inertial
characters. A nonzero $B(K)[p]$ would therefore give a stable
unramified line, a contradiction.

Composing a parametrization $\pi:X_0(N)\to E^\bullet$ with $\lambda$
multiplies its degree by $p^d$ and its Manin constant by $u$, a unit
at $p$ by \'etaleness. In \cite[Definition 2.2.2]{CGS} the dependence
on the parametrization is through the degree divided by the square of
the Manin constant. This proves (A.1).
\end{proof}

Let $\mathrm{BF}_\eta$ denote the Beilinson--Flach class of
\cite[Theorem 4.1.1]{CGS} and put
$\mathrm{BF}_{B,\eta}=\lambda_*\mathrm{BF}_\eta$. For the two Coleman
maps of \cite[Corollary 4.1.3]{CGS} set
\[
 \mathrm{Col}_{g,B}=\mathrm{Col}_g\circ(j_*^+)^{-1},
 \qquad
 \mathrm{Col}_B=u^{-2}\mathrm{Col}_{E^\bullet}\circ(j_*^-)^{-1}.
\]
For $\mathrm{Col}_g$ we extend both source and target to the completed
unramified coefficient ring before comparing cokernels.
The kernels and cokernels are unchanged up to isomorphism. With
$\mathrm{pr}^-$ denoting the ordinary projection, the evaluations are
\begin{align*}
 \mathrm{Col}_{g,B}(\mathrm{loc}_v\mathrm{BF}_{B,\eta})
    &=L_p^{\mathrm{Gr}}(f(\eta)/K),\\
 \mathrm{Col}_B(\mathrm{pr}^-\mathrm{loc}_{\bar v}\mathrm{BF}_{B,\eta})
    &=p^d u^{-2}L_p^{\mathrm{PR}}(E^\bullet(\eta)/K)
      =L_p^{\mathrm{PR}}(B(\eta)/K).
\end{align*}
Here $f$ is the common newform. Twisting and deleting Euler factors
commute with the scalar in (A.1). The Euler system divisibility of
\cite[Theorem 4.3.1]{CGS} holds after inverting $p$, so it too is
transported by $\lambda$.

\subsection{Specialization at the two augmentations}

Write $\Lambda^\pm=\Zp[[\Gamma^\pm]]$. For
$\eta:\Gamma^-\to 1+p\Zp$ put $A_\eta=B[p^\infty](\eta)$,
$T_\eta=T_pB(\eta)$ and $V_\eta=T_\eta[1/p]$. Let $\Sigma$ consist of
the places over $pN$ and infinity. For finite $L/K$ in either tower
let $S_\eta(L)$ be the kernel of
\[
 H^1(G_{L,\Sigma},A_\eta)\longrightarrow
 \bigoplus_{\substack{w\in\Sigma(L),\ w\ {\rm finite}\\w\nmid v}}
 H^1(L_w,A_\eta),
\]
and take direct limits upstairs. This gives the relaxed condition at
$v$ and the strict condition at $\bar v$. Write $F_\eta^\pm$ for
characteristic series of the duals over $K_\infty^\pm$ when torsion.
We give a direct comparison for use in \cite[(7.10)]{CGS}.

\begin{result}{Lemma A.2}\hypertarget{statement.A.2}{}
For $\eta$ sufficiently close to $1$, if $S_\eta(K_\infty^-)^\vee$
is torsion and $F_\eta^-(0)\ne 0$, then $S_\eta(K_\infty^+)^\vee$
is torsion and
\[
 F_\eta^+(0)\overset{p}{\sim}F_\eta^-(0).
\]
\end{result}

\begin{proof}
Lemma A.1 and the pro-$p$ property give $A_\eta(K_\infty^\pm)=0$.
Indeed, a nonzero invariant of order $p$ upstairs would give a nonzero
fixed vector downstairs in the resulting representation of a finite
$p$-group. Restriction embeds $S_\eta(K)$ in
$S_\eta(K_\infty^-)^{\Gamma^-}$, finite by the hypothesis on
$F_\eta^-(0)$. The corresponding rational kernel for $V_\eta$ is
therefore zero. Its image in $S_\eta(K)$ is divisible and hence
zero, so the kernel is contained in the image of compact cohomology,
a lattice in rational cohomology.

For each finite $w\in\Sigma$ away from $p$, $H^1(K_w,V_{\eta^{\pm1}})=0$ for $\eta$ near
$1$. This follows from local duality and the Euler characteristic,
since invariants and dual invariants vanish at $1$ and hence in a
neighbourhood. The same vanishing of invariants holds at $p$.
Complex conjugation exchanges $v$ and $\bar v$ and inverts $\eta$.
Thus the rational kernel for the orthogonal local conditions is also
zero. The corresponding compact kernel in
$H^1(G_{K,\Sigma},T_{\eta^{-1}})$ is torsion-free by $B(K)[p]=0$,
hence zero. Poitou--Tate duality gives surjectivity of the displayed
localization at $K$ and $H^2(G_{K,\Sigma},A_\eta)=0$. For the latter
assertion the everywhere strict compact kernel and all local groups
in degree two vanish.

Fix one sign and write $\Gamma_0=\Gamma^\pm$. Let $C_\infty$ and
$P_\infty$ be the global and local terms of the displayed map over the
tower. Hochschild--Serre identifies $C_\infty^{\Gamma_0}$ with the
global term at $K$ and gives $(C_\infty)_{\Gamma_0}=0$ by the vanishing
in degree two. Local restriction onto $P_\infty^{\Gamma_0}$ is
surjective since the decomposition groups have $p$-cohomological
dimension at most one. Thus
$C_\infty^{\Gamma_0}\to P_\infty^{\Gamma_0}$ is onto. Applying
$\Gamma_0$-cohomology to the short exact sequence with last term
the image of localization upstairs gives
$S_\eta(K_\infty^\pm)_{\Gamma_0}=0$. The snake lemma gives
\[
 \#S_\eta(K_\infty^\pm)^{\Gamma_0}
 =\#S_\eta(K)\prod_w
   \#H^1\bigl(\Gamma_w^\pm,A_\eta(K_{\infty,w}^\pm)\bigr),
 \tag{A.2}
\]
where $w$ runs over the places in the local target at $K$ and
$\Gamma_w^\pm$ is the decomposition group of a chosen place above $w$.

At $w\nmid p$ both local towers are the unramified $\Zp$-extension.
Indeed, the cyclotomic Frobenius is nontrivial. In the anticyclotomic
quotient, for $w^h=(a)$ the pro-$p$ image of $a/\bar a$ at $p$ is
nontrivial by class field theory, since $w\ne\bar w$ and $a/\bar a$
cannot be a root of unity. The common correction is finite by
inflation--restriction and finiteness of $H^1(K_w,A_\eta)$.

At $\bar v$ the invariants $A_\eta(K_{\infty,\bar v}^\pm)$ are finite.
In the anticyclotomic tower $\eta$ restricts trivially upstairs. The
local extension has finite residue degree since inertia is open by
local reciprocity. The unramified quotient has Frobenius eigenvalue
$\alpha$, which is not a root of unity, and the connected line still
has nontrivial tame inertia. In the cyclotomic tower the same argument
works at $\eta=1$ and persists near $1$ by testing a fixed Frobenius
lift in the kernel of the cyclotomic projection and an inertia
element. For a finite module over a procyclic $\Zp$-group, invariants
and coinvariants have the same order. Thus the local factor at $\bar v$
is $\#H^0(K_{\bar v},A_\eta)$ for either sign. The right side of (A.2)
is finite and independent of the sign. Finiteness of the invariants
implies torsion of the dual. The one-variable Euler characteristic
formula \cite[Lemma 4.2]{Gr} now gives the comparison.
\end{proof}

\subsection{Cyclotomic descent}

We apply the preceding comparisons in the three steps of
\cite[\S7.2]{CGS}. For characteristic ideals involving unramified
coefficients, extend scalars to the completed ring of integers of the
maximal unramified extension of $\Qp$. This extension is faithfully
flat. The notation $\overset{p}{\sim}$ again means equality up to
a unit.

\medskip\noindent
\textit{Anticyclotomic input.}
Let $L_{\mathrm{BDP}}$ denote the function of
\cite[Theorem 2.3.1]{CGS}. Apply \cite[Theorem 3.0.8, (IMC2)]{KY} to
$B$. The weight is $2$, the primes dividing $pN$ split, and Lemma A.1
gives $H^0(K,B[p])=0$. The unramified and strict conditions give the
same characteristic ideal here, as explained in the proof of that
theorem. At the split bad primes the residue field upstairs has
$p$-cohomological dimension zero. At the strict prime above $p$, the
unramified group is finite since the inertia invariants are cofinitely
generated with finite Frobenius invariants, by the local argument in
Lemma A.2. Interchanging the two primes by conjugation inverts the
anticyclotomic variable.

Twisting the anticyclotomic module amounts to a change of variable in
$\Lambda^-$. Thus $F_\eta^-(0)$ is the evaluation of the untwisted
series at $\eta$ or $\eta^{-1}$ up to a unit. Along a sequence of
nontrivial crystalline $\eta$ tending to $1$, we have, for both signs,
\[
 v_p\bigl(F_{\eta^{\pm1}}^-(0)\bigr)
    =v_p\bigl(L_{\mathrm{BDP}}(\eta)\bigr)<\infty.
 \tag{A.3}
\]
Take infinity types $(n,-n)$ with $n>0$ divisible by $p-1$ and tending
$p$-adically to zero. For example, raise each ideal prime to $p$ to
the class number of $K$, take the ratio of a generator to its conjugate,
and raise this ratio to $p-1$. Since the units of $K$ are $\{\pm1\}$,
this gives an unramified algebraic Hecke character. Its $p$-adic avatar
has values in $1+p\Zp$ and factors through $\Gamma^-$. Take successive
$p$-powers, choosing the sign of the infinity type as above. Use the
same CM periods in \cite[Proposition 2.1.1]{KY} and
\cite[Theorem 2.3.1]{CGS}. At weight two their interpolation formulas
agree in valuation since the powers of two and the values at the level
ideal are units.

To check independence of the direction of twisting in (A.3), write a
nonzero series as $T^a g(T)$ with $g(0)\ne 0$. For $z\ne 1$ sufficiently
close to $1$, the valuations at $T=z-1$ and $T=z^{-1}-1$ are both
$a v_p(z-1)+v_p(g(0))$. Apply this to the two anticyclotomic series,
using nonvanishing from \cite[Theorem 2.3.1]{CGS} and the interpolation
comparison just made.

\medskip\noindent
\textit{Twisted divisibility.}
Let $P_\eta$ and $G_\eta$ be the cyclotomic projections of the twisted
Perrin-Riou and Greenberg functions above. Write $F_\eta^{\mathrm{ord}}$
for the characteristic series of the ordinary cyclotomic dual for
$B(\eta)$ over $K_\infty^+$. We have $P_1\ne 0$ by
\cite[Proposition 2.2.4]{CGS} and Rohrlich's theorem. Thus $P_\eta\ne 0$
for $\eta$ close to $1$, while
$G_\eta(0)\overset{p}{\sim} L_{\mathrm{BDP}}(\eta)$ by
\cite[Proposition 2.4.5]{CGS} in compatible coordinates.

We first justify specializing the local terms of
\cite[(4.2)--(4.3)]{CGS}. Over the two-variable algebra
$R=\Zp[[\Gamma^+\times\Gamma^-]]$ take the untwisted maps and specialize
an anticyclotomic generator $\gamma^-$ to $z=\eta(\gamma^-)$, or its
inverse according to convention. At $(p,\gamma^--1)$ the local
complexes of both ordinary lines are free of rank one in degree one.
Indeed, in the residue field the cyclotomic twist still has infinite
image, so both invariants and dual invariants vanish as in Lemma 3.1.
The Coleman maps are isomorphisms there. A nonunit between free lines
would have a height-one divisor, contradicting the pseudo-nullity of the
cokernel. This argument also works over the completed unramified
coefficient ring.

The local groups in degree two are pseudo-null. The decomposition
group at either prime over $p$ has rank two, so there are finitely many
primes above it. By local duality the duals of the degree-two groups
are finite sums of subgroups of discrete dual lines and hence
cofinitely generated over $\Zp$. To see the rank assertion, the primes
over $p$ give the two local unit directions by global class field theory,
since the units of $K$ are finite. A principal power $\bar v^h=(a)$
gives a uniformizer power at $\bar v$ whose image in the other unit
direction has infinite order since $a$ is not a root of unity.
The same holds at $v$.

The height-two primes in the support of each of these pseudo-null
modules or Coleman cokernels form a finite set. Only
$(p,\gamma^--1)$ could contain $\gamma^--z$ for two distinct
$z\in 1+p\Zp$, since it would contain their difference and hence $p$.
This prime was already excluded. Consequently, for all but finitely
many choices of $z$, both the quotient and the kernel of multiplication
by $\gamma^--z$ on each such module have finite length. By the
cohomology sequence for this multiplication the specialized Coleman
maps identify the local lines with their targets at every height-one
prime of the one-variable ring. The ordinary submodule and quotient
in local cohomology give these same lines there, since $H^0$ of the
compact quotient vanishes and $H^2$ of the compact submodule has
finite length.

For clarity we specify the conditions away from $p$ in duality.
At $w\mid N$ we use the full compact local group opposite the zero
discrete condition. Enlarging a compact zero condition in this way
adds only a torsion quotient. Indeed the local compact $H^1$ is
finitely generated over $\Zp$, by local duality and the finite number
of places in the unramified cyclotomic tower above $w$. More explicitly,
over the local tower the residue field has $p$-cohomological dimension
zero and $H^1$ with discrete coefficients embeds in inertia cohomology,
which is cofinitely generated over $\Zp$. This enlargement preserves the
Euler system bound since it multiplies the characteristic ideal of the
compact quotient by an integral ideal.

The image $P_\eta\ne 0$ gives a nonzero cyclotomic Beilinson--Flach
class. Thus \cite[Theorem 4.3.1]{CGS} gives rank one of the compact
ordinary--relaxed module and torsion of the dual ordinary--strict
module with inverse twist. The compact module is torsion-free by
$B(K)[p]=0$. Indeed, reduction of the global Iwasawa complex modulo
its maximal ideal has vanishing $H^0$ by Lemma A.1. Its minimal free
model therefore starts in degree one, so its $H^1$ and the compact
Selmer submodule are torsion-free. Both relevant localizations are
injective because the two reciprocity images are nonzero. In
particular the compact ordinary--ordinary kernel is zero. The
ordinary sequence \cite[(4.3)]{CGS} now gives torsion of the discrete
ordinary dual and
$(P_\eta)\subseteq(F_\eta^{\mathrm{ord}})$ after inverting $p$.
Here conjugation interchanges the two twists for the ordinary pair.

For the integral step put $S'=\{w:w\mid N\}$ and relax the discrete
conditions there. Write $D_\eta$ for the product of characteristic
series of the added local duals, with the inverse twist on the
discrete side. The vanishing of the dual compact ordinary kernel just
proved gives surjectivity of the discrete localization by
Poitou--Tate duality. Hence the twisted version of \cite[(3.3)]{CGS}
gives
\[
 (F_\eta^{\mathrm{ord},S'})=(D_\eta F_\eta^{\mathrm{ord}}).
\]
The local duals are finitely generated over $\Zp$ as above, so
$\mu(D_\eta)=0$. If $\eta\equiv 1\pmod{p^m}$, their series may be
chosen with $D_\eta\equiv D_1\pmod{p^m}$. Indeed, at each $w\mid N$
the twist is unramified and factors locally through the open
cyclotomic decomposition group. On its group ring the twist scales
the Frobenius generator by a unit congruent to $1$ modulo $p^m$.
Extending scalars from this group ring to $\Lambda^+$ gives the
series for all places above $w$.

Put $P_\eta^{S'}=D_\eta P_\eta$ for this comparison. At $\eta=1$
these are the usual deleted factors up to a unit by
\cite[Proposition 3.3.2]{CGS}. W\"uthrich's \cite[Theorem 16]{Wu}
for $B$ and $B^K$, projected to the trivial finite branch, together
with \cite[Propositions 2.2.4 and 3.3.1]{CGS}, gives
$(P_1^{S'})\subseteq(F_1^{\mathrm{ord},S'})$ integrally.
For $\eta\equiv1\pmod{p^m}$ specialization of the integral two-variable
series gives $P_\eta\equiv P_1\pmod{p^m}$, as in \cite[Lemma 2.5.1]{CGS}.
Multiplication by the congruent $D$-factors gives the first congruence
below. The second follows from \cite[Proposition 3.4.4]{CGS} applied to
$B$ and $\eta^{-1}$. For suitable generators,
\[
 P_\eta^{S'}\equiv P_1^{S'},\qquad
 F_\eta^{\mathrm{ord},S'}\equiv F_1^{\mathrm{ord},S'}
 \pmod{p^m}.
\]
The global invariant hypothesis holds by Lemma A.1. For
$m>\mu(P_1^{S'})$ the congruences give
$\mu(F_\eta^{\mathrm{ord},S'})\leq\mu(P_\eta^{S'})$.
Removing the common factors gives the required integral divisibility.

\medskip\noindent
\textit{Equality and return to the original curve.}
Let $U_\eta$ be the quotient of the compact ordinary--relaxed Selmer
module by the cyclotomic Beilinson--Flach class and $Z_\eta$ the dual
of the discrete ordinary--strict group with inverse twist. Write
$X_{\eta^{-1}}^+=S_{\eta^{-1}}(K_\infty^+)^\vee$ and let
$X_\eta^{\mathrm{ord}}$ denote the dual with both conditions ordinary.
Here the compact group has full conditions away from $p$ at primes over $N$.
If $U_\eta^0$ denotes the quotient with the original compact conditions,
$U_\eta/U_\eta^0$ embeds in the sum of the corresponding local compact
groups. Hence, over $\Lambda^+[1/p]$,
\[
 \characteristic(U_\eta)\subseteq\characteristic(U_\eta^0)
       \subseteq\characteristic(Z_\eta).
\]
Using the local identifications above, the two Poitou--Tate sequences
of \cite[\S4.2]{CGS} read, up to finite-length errors,
\begin{align*}
 0&\longrightarrow U_\eta\longrightarrow\Lambda^+/(P_\eta)
    \longrightarrow X_\eta^{\mathrm{ord}}\longrightarrow Z_\eta
    \longrightarrow 0,\\
 0&\longrightarrow U_\eta\longrightarrow\Lambda^+/(G_\eta)
    \longrightarrow X_{\eta^{-1}}^+\longrightarrow Z_\eta
    \longrightarrow 0 .
\end{align*}
Scalar extensions are implicit. We retain the inverse twist for the
mixed pair since conjugation also exchanges $v$ and $\bar v$. Taking
lengths at height one in the two rows gives
\[
 (P_\eta)(F_{\eta^{-1}}^+)=(G_\eta)(F_\eta^{\mathrm{ord}}),
 \qquad (G_\eta)\subseteq(F_{\eta^{-1}}^+).
\]
By Lemma A.2 and (A.3), $F_{\eta^{-1}}^+(0)$ and $G_\eta(0)$ have
the same finite valuation. The quotient therefore has unit constant
coefficient. Equality in the mixed divisibility gives
$(P_\eta)=(F_\eta^{\mathrm{ord}})$ by the same two exact sequences.

Multiplying by $(D_\eta)$ and applying the congruences gives equality
of the untwisted imprimitive ideals modulo $p^m$ for arbitrarily large
$m$. The ideals are $p$-adically closed by Krull intersection.
Cancelling the common factors gives $(P_1)=(F_1^{\mathrm{ord}})$.
By \cite[Propositions 2.2.4 and 3.3.1]{CGS} this is the product
equality for $B$ and $B^K$. The two individual inclusions of
\cite[Theorem 16]{Wu} must therefore be equalities. Finally
\cite[Proposition 3.2.3]{CGS} transfers the untwisted cyclotomic
equality from $B$ to $E$ with its own N\'eron period.

\medskip
\noindent\textbf{Acknowledgments.}
The construction in \S4 was inspired by the use of auxiliary primes in
\cite[\S4]{OAI}. OpenAI's ChatGPT assisted in developing the single-prime
argument and the lattice comparison in Appendix~A, checking intermediate
steps and preparing the manuscript.

\medskip
\begingroup\small\noindent
\textit{2020 Mathematics Subject Classification.} Primary 11R23, 11G05.
Secondary 11F67, 11G40.\par
\noindent\textit{Key words and phrases.} Elliptic curves, Iwasawa theory, Euler systems,
$p$-adic heights, Birch and Swinnerton-Dyer conjecture.\par
\endgroup

\bigskip
\begingroup
\small
\noindent\textbf{Yangyu Fan}\quad School of Mathematics and Statistics,
Beijing Institute of Technology, Beijing 100081, China.\\
\href{mailto:yangyu.fan@bit.edu.cn}{\texttt{yangyu.fan@bit.edu.cn}}

\medskip
\noindent\textbf{Xin Wan}\quad Morningside Center of Mathematics,
Academy of Mathematics and Systems Science, Chinese Academy of Sciences,
Beijing 100190, China.\\
\href{mailto:xwan@math.ac.cn}{\texttt{xwan@math.ac.cn}}
\endgroup

\clearpage
\phantomsection
\addcontentsline{toc}{section}{References}
\begingroup\small
\setlength{\emergencystretch}{2em}
\interlinepenalty=9000

\endgroup
\end{document}